\documentclass[12pt,oneside]{article}
\usepackage[letterpaper,textwidth=5.95in,textheight=8.45in,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,graphicx,xcolor}
\usepackage{fancyhdr}
\definecolor{ink}{RGB}{22,55,83}
\usepackage[colorlinks,allcolors=ink,pdfauthor={David Ganz},pdftitle={NP-hardness of smoothability of finite algebras and equations of the smoothable locus}]{hyperref}
\newcommand{\tightlist}{\setlength{\itemsep}{1pt}\setlength{\parskip}{1pt}}

\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\begin{document}
\title{\color{ink}\bfseries NP-hardness of smoothability\\of finite algebras and equations\\of the smoothable locus}
\author{David Ganz}
\date{December 2026}
\maketitle
\begin{abstract}
We prove that deciding smoothability after complexification is NP-hard for commutative unital algebras given by integer multiplication tables, even with polynomially bounded entries in unary. The algebras are local, with radical cube zero and socle equal to the radical square. We recover a commuting extension from compressed operators by identifying the rotation action on traceless symmetric matrices. Quadratic interpolation makes this recovery continuous along arbitrary smoothings, with no ideal marked. Both positive and negative instances pass the tangent-dimension test for smoothability. We also construct affine-linear families of local algebras on which the ideal of the reduced smoothable locus pulls back to any prescribed polynomial ideal, including nonradical ideals. The same section ideals occur for minimal border rank of multiplication tensors and simultaneous powers.
\end{abstract}
\begin{center}\small
\textit{2020 Mathematics Subject Classification.}
14C05, 13E10, 15A69, 68Q17.\\[0.6em]
\textit{Keywords.} Smoothability, Hilbert schemes of points,\\
commuting extensions, border rank, NP-hardness.
\end{center}
\clearpage
{\small\linespread{1.025}\selectfont
\tableofcontents\par}
\clearpage

\section{The decision problem}\label{the-decision-problem}

An algebra of dimension \(L\) over \(\mathbb C\) is smoothable if its multiplication, written in any ordered basis, belongs to the closure of the orbit of componentwise multiplication on \(\mathbb C^L\). A change of basis acts on all three slots by the same change, with the appropriate contravariance. Write \(\mathcal S_L\) for this closure with its reduced structure. We work in the affine space of all bilinear maps on a fixed vector space. We do not include a choice of unit as an additional coordinate.

\begin{theorem}\label{main}
It is NP-hard under deterministic polynomial-time many-one reductions to decide, from rational structure constants of a finite commutative associative unital algebra, whether its complexification is smoothable. The inputs can be restricted to split-residue-field local algebras with maximal ideal $\mathfrak m$ satisfying
\[
 \mathfrak m^3=0,\qquad
 \operatorname{Soc}(A)=\mathfrak m^2.
\]
On these inputs a linear functional on $\mathfrak m^2$ makes the induced product pairing on $\mathfrak m/\mathfrak m^2$ nondegenerate. One can require integer entries bounded in absolute value by a polynomial in $L=\dim A$, supplied in signed unary notation.
\end{theorem}

This answers the ordinary smoothability question in \cite[Question~11.1]{Ganz}. In that work a nested problem records an ideal in addition to the algebra. Its specialization must remain the specified ideal. A smoothing of the underlying product can select a different limit ideal. Consequently, forgetting the ideal need not preserve the reverse implication of a reduction. The distinction persists even when the ideal in the special fibre seems natural from the presentation. Here the only datum submitted to the decision procedure is a multiplication table. Neither an algorithm recognizing a preferred ideal nor a requirement on how an ideal moves will enter the proof.

The nondegeneracy in Theorem \ref{main} concerns the first graded piece. For example a linear functional on the entire algebra pairs a socle element only with the constant component of the other factor. With socle dimension greater than one that pairing always has a kernel. The theorem therefore gives no hardness assertion for Gorenstein algebras. Dimensions grow, and no upper complexity class for the decision problem is claimed.

\subsection{Why use a larger algebra?}\label{why-use-a-larger-algebra}

A tuple of operators is called principal here when it belongs to the closure of the tuples diagonal in some common basis. The basis may vary through the approximation. With a nondegenerate symmetric form fixed we also use the closure of tuples diagonal in a common orthogonal basis. In the latter condition the metric is fixed throughout and orthogonality is bilinear, even over \(\mathbb C\). We will need just the following two implications for our input family.

\[
\begin{aligned}
\text{satisfiable}&\ \Longrightarrow\ \text{orthogonal approximation},\\
\text{principal}&\ \Longrightarrow\ \text{satisfiable}.
\end{aligned}
\]

Between these two tests we insert smoothability. An enlarged space carries diagonal operators on auxiliary points and the original tuple on a complementary summand. Compression loses their mutual commutativity. The resulting commutators retain the part of the enlarged space generated by quadratic evaluations. In coordinates this part has the dimension of traceless symmetric matrices. We recover the metric of the indexing space from a linear system whose coefficients are the commutators. A second linear system then recovers the lost quadratic evaluations up to a scalar. One bivector fixes its square. The remaining coefficients follow from injective systems.

There are two reasons that uniqueness alone would be insufficient here. First, approximating point configurations have no prescribed relation to our auxiliary points. They may have very poorly conditioned bases. Second, even unique solutions of varying equations can diverge at the parameter of interest. We use a maximal rank bound valid for \emph{all} the configurations, followed by fixed nonzero minors at the constructed table. These give local coordinate formulas with denominators that stay nonzero. We will also need those formulas off the smoothable locus for a question about equations.

\subsection{Equations and multiplicities}\label{equations-and-multiplicities}

\begin{theorem}\label{sections}
Given a finitely generated ideal $I$ of a complex polynomial ring, there are an integer $L$ and an affine-linear embedding $\mu$ of the parameter space into tables satisfying the structural conditions of Theorem \ref{main} such that
\[
                 \mu^* I(\mathcal S_L)\cdot\mathbb C[t]=I .
\]
Here $t$ denotes the full parameter tuple. The length is polynomial in the size of algebraic branching programs for generators, including the parameter count.
\end{theorem}

This statement includes, for instance, ideals generated by a high power of one coordinate. Equality on closed points could never detect that exponent. The proof will keep track of two different operations. One takes a reduced orbit closure in the ambient space. The other pulls its ideal back along an affine-linear embedding. The latter can create nilpotents. Results about singularities of Hilbert schemes and Hilbert function strata \cite{E,J} concern different spaces and different local comparisons. Theorem \ref{sections} does not identify the singularity of the ambient orbit closure with that of its section.

The two theorems have separate endings. The first uses a Boolean system with all coordinates of every nonzero solution nonvanishing. Its reduction requires no analytic ideal comparison and no ground-field descent. The second uses a larger linear construction with repeated coordinates and a distinguished square. The extra square absorbs one quadratic entry to keep the output affine in the input. The field argument gives a further interpretation of the same construction for split degenerations. We distinguish that test from smoothability after algebraic closure.

\subsection{Background and conventions}\label{background-and-conventions}

We work over $\mathbb C$ through Section~7 except when discussing the rational encoding. Sections~8 and~9 specify the base field explicitly. Our methods for commuting extensions are compared with \cite{K} in Section~5. The symmetric version of the circuit and collision method of \cite{Ganz} is proved in full in Sections~2 and~3.

For complex orbits all limits below may be taken in the ordinary topology. Indeed an orbit is constructible, contains a Zariski open dense subset of its irreducible closure for a connected acting group, and that open subset is Euclidean dense. The same argument component by component applies to constructible images of parameter spaces. We use the elementary fact that the rank of a matrix cannot increase at a limit. A nonzero minor at the limit persists nearby.

We use column vectors, transpose without conjugation, and \(u\wedge v=uv^t-vu^t\). A symmetric tensor \(uv\) in a symmetric square denotes \((uv^t+vu^t)/2\) when interpreted as a matrix. A matrix of a bilinear form carries vectors to covectors. A bivector carries covectors to vectors. This distinction lets us work on subspaces whose inherited form may be singular. The letters \(d,n,N,L\) count operators, the dimension of the original tuple, the first graded dimension of the algebra and the total algebra dimension. Local symbols for auxiliary counts are specified where used.

\subsection{Where the problem sits in the literature}\label{history}

\paragraph{Tables, points and the quadratic stratum.}
A multiplication table with a basis retains more coordinates than the
isomorphism class of the corresponding scheme of points. In Poonen's
description of based finite algebras, the additional choice of a generating
tuple relates tables to embedded schemes \cite[Proposition~4.1 and
Remark~4.5]{rcPoonen}. His description of the \'etale locus
\cite[Section~6]{rcPoonen} explains why the split orbit is the starting
point over the complex numbers. Locally at a unital product the choice of
unit omitted from our ambient coordinates is recovered by an inverse
matrix. Proposition~\ref{embedded} makes the passage to points explicit
for this reduction. In particular both the presentation and the length
of the embedded scheme can be read from the reduction.

In length eight the description of Cartwright, Erman, Velasco and Viray
\cite[Theorems~1.1 and~1.3]{rcCEVV} singles out Hilbert function
$(1,4,3)$ and identifies the divisor where the second component meets
the smoothable one in embedding dimension four. Erman and Velasco
\cite[Theorems~1.2 and~1.4, Propositions~3.1 and~3.2]{EV} study the
general Hilbert function $(1,N,m)$ through quadrics and syzygies.
Their configuration description is particularly relevant here. We need
to retain the weights of the affine relations when taking limits of
those quadrics. This retention produces a metric, and the metric makes
it possible to recover the uncompressed operators.

Recent results illustrate why specifying which parameters vary matters.
Ga{\l}\k{a}zka, Keneshlou and \v{S}ivic \cite{rcGKS} treat lengths nine
and ten, including smoothability there for local algebras of socle
dimension two. Zhao \cite[Theorem~1.1]{Zhao} studies the one-step loci
in embedding dimension five with last graded dimension from six to
fifteen. Barritz \cite{Barritz} considers a two-parameter Cauchy family
with three output quadrics and varying embedding dimension. These
regimes differ from the one here. Our Boolean instances have Hilbert
function
\[
       (1,N,m),\qquad m=d+1,\qquad N=m(m+1)-1.
\]
Both parameters grow. In particular our construction does not give a
hardness result for nets of three quadrics. We use none of the
classifications of special families as a premise.

\paragraph{Detection by equations.}
The tangency flattening of Dole\v{z}\'alek and Micha{\l}ek
\cite[Corollary~3.9]{DM} gives a test for exceeding the minimal border
rank. Dole\v{z}\'alek, Jagie{\l}{\l}a, Oszer, Seynnaeve and Stastny
\cite[Theorem~1.1]{DJOSS} identify its rank excess for a multiplication
tensor with a tangent-dimension deficit. We apply their identity in
Proposition~\ref{tg}. On the instances constructed here a family of
variations of the quadratic relations alone has dimension greater than
that of the distinct-point locus. Consequently even the negative
instances pass this particular necessary test for smoothability.
The tangent argument used in our proof takes place on a different
scheme, the rank-one section of a recovered matrix space.

\paragraph{From tensor problems to unmarked algebras.}
The relation between homogeneous quadratic feasibility and rank-one
members of a matrix space is central to the minrank reduction of
Bl\"aser, Ikenmeyer, Lysikov, Pandey and Schreyer
\cite[Theorem~8.7]{BILPS}. Here existence of a rank-one point by
itself would convey no information. In our negative instances the
matrix space already contains many such points. Their exact number
and their projective tangent spaces determine whether a further
projector can specialize into the same space.

The earlier reduction of \cite[Theorem~6.6]{Ganz} treats concise
tensors. Theorem~9.6 there concerns a nested degeneration, and
Corollary~9.17 exhibits failure of the implication obtained by
forgetting the ideal, already in length fourteen. The present argument
does not require deciding smoothability of the old idealizations.
Instead it places a self-adjoint tuple on an additional summand of a
space of functions on auxiliary nodes. The map back to the tuple
is obtained from the table near the constructed point. We prove both
directions, including the circuit construction, without invoking a
hardness conjecture for another tensor class.

\paragraph{Three meanings of universality.}
Erman's result for punctual Hilbert function strata
\cite[Theorem~1.2]{E} uses smooth equivalence of singularities.
Jelisiejew \cite[Theorem~1.3]{J} obtains Murphy's law up to retraction
for the Hilbert scheme of points in affine sixteen-space over the
integers. Theorem~\ref{sections} concerns the ideal induced on a
specified affine subspace of a reduced orbit closure over $\mathbb C$.
Even a smooth ambient variety can have a nonreduced linear section,
as the line $y=0$ on the parabola $y=x^2$ shows. We therefore treat
the assertion about reduced analytic germs in Section~12 separately.

\subsection{Guide to the proof}\label{guide}
Sections~2 and~3 give the two implications about tuples needed for
the decision problem. Section~4 expresses smoothings by a quotient
with a distinguished isotropic vector. Section~5 reconstructs an
extension at maximal commutator image dimension. Section~6 forces
that dimension by interpolation, and Section~7 gives the table and
the complexity bounds. This completes Theorem~\ref{main}.

Sections~8 and~9 replace the Boolean input by the coefficient space
of a quadratic system and study splitting over the ground field.
Section~10 proves equality of ideals. Section~11 transfers it to
higher products. Sections~12 and~13 concern respectively the local
analytic geometry and variation of the ground field. Section~14
gives finite checks of the reconstruction equations. The checks are
independent of the general proof.

\section{A fixed rational frame with a unique dependence}\label{a-fixed-rational-frame-with-a-unique-dependence}

Put \(c=40\), \(\ell=4c\), and let \(D\) be a diagonal matrix with \(2c\) entries each of \(+1\) and \(-1\). There is a rational \(c\times\ell\) matrix \(Y\) with columns \(y_j\) such that

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(YDY^t=0\) and every \(c\) columns are independent.
\item
  If \(\operatorname{rank}(YD\operatorname{diag}(a)Y^t)\le2\) for complex \(a\), then all but at most two entries of \(a\) are equal.
\end{enumerate}

Consequently the only dependence among the squares \(y_j y_j^t\) is the displayed signed one. Their span has exactly these projective rank-one points, all reduced.

\subsection{Genericity argument}\label{genericity-argument}

Work first over \(\mathbb C\). Rescale columns by square roots of the signs so the equation reads \(YY^t=0\). The variety of full row rank isotropic frames is smooth and irreducible. Indeed the special orthogonal group acts transitively by extension of a hyperbolic basis, correcting determinant on the nonzero orthogonal remainder. Here one uses the standard connectedness of the complex special orthogonal group. Equivalently the frame equations have surjective differential at full row rank, with transitivity giving irreducibility from that of the group. The open condition that every \(c\) columns be independent is nonempty since each individual minor can be made nonzero by permuting \([I,\sqrt{-1}I,0]\) and there are finitely many.

Fix a diagonal matrix \(R=\operatorname{diag}(a)\) and let \(s\) be the minimum rank of \(R-\lambda I\) over scalars. For \(3\le s\le2c-3\), using just the \(s\) remaining columns gives

\[
\operatorname{rank}(YRY^t)\ge 2\min(c,s)-s\ge3
\]

by the matrix product rank inequality.

Suppose \(s\ge2c-2\). Write \(U\) for the row space. Every \(R-\lambda I\) is injective on \(U\), since a row combination vanishing on at least \(c\) positions vanishes everywhere. Put \(k=c/2=20\). Choose \(k\) vectors \(u_i\in U\) so that the \(2k\) vectors \(u_i,Ru_i\) are independent. Indeed modulo the span of the previous pairs, the projection of \(U\) has rank at least two. If every projected pair were dependent, the projected map of \(R\) on \(U\) would be a scalar multiple of the projection. This follows by taking two independent images, comparing their sum and then adding kernel vectors. Thus \((R-\lambda I)U\) would be contained in a space of dimension less than \(c\), impossible.

By a fixed invertible row change at the point, take those vectors as the first \(k\) rows \(Z\). On the isotropic \(k\)-frame variety the map \(Z\mapsto ZRZ^t\) is submersive here. Indeed the joint differential of \(ZZ^t,ZRZ^t\) has no nonzero annihilator, since for symmetric \(P,Q\) the equation \(PZ+QZR=0\) forces both zero. Forgetting the remaining frame rows is smooth. Directly, given a first-row variation preserving the first Gram block to first order, choose variations of the remaining rows with prescribed pairings against the whole original independent row list to cancel all cross terms and the remaining symmetric block.

Rank at most two of the full matrix forces this \(k\)-row block to have rank at most two. The latter locus has codimension \((k-2)(k-1)/2=171\) in the symmetric matrices, by choosing an image plane and a symmetric form there. Thus for fixed \(R\) the bad locus has local codimension at least 171 at every bad point in the open frame set. The row change is fixed on each such neighborhood and costs no parameters. The incidence with \(R\) adds at most \(\ell=160\) dimensions by the fibre dimension bound. Its projection is therefore contained in a proper closed subset after taking closure. This proves the two assertions generically.

\subsubsection{Checking the incidence estimate}\label{checking-the-incidence-estimate}

The incidence above involves a quantifier over all coefficient lists. Avoiding a separately defined proper subset for each list would not suffice. Here is the dimension count in the product. Let \(\mathcal U\) be the isotropic frame open set with all maximal minors nonzero, of dimension
\[
               c\ell-c(c+1)/2 .
\]
For the rank parameter \(s\), the condition \(s\ge 2c-2\) excludes those diagonals with a prescribed large number of equal entries. It is a finite intersection of open conditions. Intersect the product of \(\mathcal U\) and this parameter set with the vanishing of the three-rowed minors of \(YRY^t\). For its projection to the diagonal parameters, fix a point of a nonempty fibre. A choice of row combinations giving the independent pairs is available at this point. The row change can be held fixed as \(Y\) varies in an open neighborhood of the point, because the independence is detected by a minor.

In these coordinates the leading compressed block takes values in a symmetric matrix space of dimension \(210\). Its rank-at-most-two subvariety has dimension \(2(20-2)+3=39\). Indeed for rank two choose the image plane, then choose a nondegenerate symmetric tensor on that plane. The locus of smaller rank has dimension at most \(20\). Surjectivity of the indicated differential gives local submersion coordinates, so the inverse image has codimension \(171\) even at points mapping to smaller ranks. The bad fibre is contained in this inverse image. The bound at all its points gives
\[
 \dim(\text{incidence})\le \dim\mathcal U-171+160
                           =\dim\mathcal U-11.
\]
Projection to \(\mathcal U\) cannot increase this dimension, including after closure of the constructible image. Thus there is a nonempty open set avoiding every such list. The complementary small-support case was handled by the matrix product inequality. At the two endpoints of that interval the bound gives exactly three, which is sufficient.

The signs cause no additional incidence condition. If \(D\) is the sign matrix and \(B\) diagonal with \(B^2=D\), then \((YB)R(YB)^t=YDRY^t\). Passing back from \(YB\) to \(Y\) preserves each column independence condition and takes the open set just obtained to a nonempty open set for the signed form. Rationality is required only on this last space.

\subsection{Rationality and the intersection}\label{rationality-and-the-intersection}

Return to the split form \(D\). Rational frames are dense. In rational hyperbolic coordinates with Gram blocks pairing two \(c\)-spaces and a residual nondegenerate block \(J\), the open chart of frames with first block invertible has rows

\[
P[I,\ K-ZJZ^t/2,\ Z]
\]

with \(P\) invertible and \(K\) skew, since the Gram equation is precisely cancellation of the symmetric part. Rational choices are Zariski dense by this chart and irreducibility. Fix one rational frame once and for all. This is a constant-size choice independent of every input. If desired it can be specified by the first rational frame in a height enumeration passing the two assertions, decidable by elimination over algebraically closed fields. No growing search enters the reduction.

Subtracting a constant from \(a\) changes no represented matrix. With support at most two, the rank is exactly the support size by column independence. This proves the dependence and point claims. A tangent to the cone of squares at \(y_j^2\) has form \(y_j v^t+v y_j^t\) and rank at most two. If rank two it would be a combination of two distinct column squares whose column span contains \(y_j\). Independence of triples makes one of them \(y_j\), but projecting both factors modulo \(y_j\) kills the tangent and leaves the other square nonzero. Rank one forces proportionality to \(y_j^2\). Thus the projective tangent space is zero at every point, proving reducedness.

\subsection{The role of the dependence and an effective choice of frame}

There are two different genericity conditions in this argument. In the first, all maximal column minors are nonzero. In the second, the compressed diagonal matrices of rank at most two are controlled \emph{simultaneously} for every diagonal parameter. The second condition does not follow just by choosing a general unrestricted list of points of the Veronese variety. In fact we prescribe a dependence with every coefficient nonzero. For comparison, Johnston, Lovitz and Vijayaraghavan \cite[Corollary~3]{rdJLV} recover planted rank-one matrices under generic choices of generators and a dimension bound. Dastidar, Weicht and Wein \cite[Corollary~2.6]{rdDWW} give an improved recovery range in a real matrix model. Neither generic sampling assumption is imposed on a list of symmetric squares with our prescribed relation. The rank-two estimate here controls infinitesimal intersections as well as the points.

For precision, the transitivity input for the frame space is the isometry extension theorem in \cite[Theorem~3.4]{rdSW}. The row spaces are totally isotropic, and the map taking one ordered list of rows to the other is an isometry on these degenerate subspaces. The ambient radical is zero. The determinant correction is possible because the orthogonal complement of the hyperbolic pairs has positive dimension. The smoothness and connectedness of the special orthogonal group used here are given in \cite[Theorem~A.1.7]{rdConrad}. Over \(\mathbb C\) a smooth connected variety has one irreducible component, since its local rings are regular and distinct irreducible components cannot meet. In the incidence estimate one can take the closure of each irreducible component's image in the diagonal parameter space. Its generic fibre dimension occurs over a nonempty open of that closure \cite[Tag 05F6, Lemma 37.30.1]{rdFibres}. Adding the dimension of that closure to the generic fibre dimension by transcendence degrees gives the dimension estimate used above.

Here is a finite certificate description of the rational choice. This removes even the need to specify a black-box elimination routine. For a candidate rational \(Y\) first check the Gram equation and all maximal minors. For each subset \(S\subseteq\{1,\ldots,\ell\}\) with \(|S|=\ell-2\) choose an anchor \(i_S\in S\). Introduce unknowns \(a_i\) and \(b_{S,j}\) over \(\mathbb C\). Impose
\[
 \sum_{j\in S\setminus\{i_S\}} b_{S,j}(a_j-a_{i_S})=1
                      \qquad\text{for every such }S
\]
together with the vanishing of all three-rowed minors of
\(YD\operatorname{diag}(a)Y^t\). The extra equations hold for some \(b\) precisely when no \(\ell-2\) of the entries of \(a\) agree. In fact a single nonzero difference suffices in each equation. Hence these simultaneous equations describe exactly the forbidden witnesses.

Denote the resulting finite list of polynomials by \(g_1,\ldots,g_M\). For a good frame the Hilbert Nullstellensatz \cite[Tag 00FV]{rdNull} gives
\[
                  1=\sum_{\nu=1}^M h_\nu g_\nu .
\]
At any fixed degree bound for the \(h_\nu\), coefficient comparison is a rational linear system. Solvability over the complex numbers implies rational solvability by row reduction. At stage \(B=1,2,\ldots\), test all candidate matrices whose reduced numerators and positive denominators are bounded in magnitude by \(B\), allowing multipliers of total degree at most \(B\). Use a fixed ordering of candidates at a stage. A successful identity excludes every bad witness, and the existence proof gives a rational candidate and a finite degree for which the search succeeds. The search time is a constant independent of the instance. Its potential size is a limitation for implementing the reduction in practice.

\section{A symmetric circuit reduction}\label{a-symmetric-circuit-reduction}

We build rational self-adjoint tuples with \(d=n-1\) operators on an \(n\)-space. All pairwise products vanish. On positive instances they are limits of tuples diagonal in orthogonal bases. On negative instances they are not even limits of simultaneously diagonalizable tuples under unrestricted similarity.

The circuit and collision strategy comes from \cite[Sections~3--6]{Ganz}. We need the factors on the two sides of each matrix to coincide. The following construction includes the symmetric lift and the orthogonal degeneration.

\subsection{A bounded-rank basis}\label{a-bounded-rank-basis}

Start with the NP-complete problem of not-all-equal three-literal satisfiability. One can obtain this from three-SAT by replacing each clause \((a,b,c)\) with \(\operatorname{NAE}(a,b,s)\) and \(\operatorname{NAE}(\neg s,c,F)\) using a fresh \(s\) and a shared variable \(F\). Global complementation permits \(F\) false. If \(a=b\) the first constraint forces \(s=\neg a\), and if they differ one can set \(s\) false.

Use one homogeneous variable per occurrence, representing the underlying variable before negation. Link consecutive occurrences of each variable by a path with one fresh intermediate variable per link and impose \((z_i-z_j)^2=0\) on each path edge. Impose \(z_i^2-z_{i+1}^2=0\) along an enumeration of all variables. For every clause with signs \(\sigma_i\in\{1,-1\}\) impose

\[
(\sigma_i z_i+\sigma_j z_j+\sigma_k z_k)^2-z_i^2=0.
\]

All occurrence positions are distinct. Nonzero complex solutions scale to signs, and the last equation excludes precisely three equal signed literals. Thus solutions correspond to satisfiability and have every coordinate nonzero. Use nonempty instances.

Write \(b\) for the number of variables and \(f\) for the number of equations. For each quadric let \(\Lambda_j\) be its linearization replacing \(z_i z_k\) by \(S_{ik}\). Form

\[
W_0=\{\operatorname{diag}(S,\Lambda_1(S),\ldots,\Lambda_f(S)): S\in\operatorname{Sym}_b\}.
\]

Every nonzero rank-one point comes from a solution square, since \(S\) is then nonzero and all extra blocks vanish. The standard symmetric matrix basis in \(S\) gives a basis \(P_1,\ldots,P_s\) of \(W_0\), \(s=b(b+1)/2\). Every solution square has all basis coefficients nonzero. Each diagonal basis entry occurs in at most two square-chain equations, two path equations and one clause, and each off-diagonal one in at most one path or clause. Thus \(\operatorname{rank}P_j\le6\). Also \(f\le4b\), so \(b+f\le5b\).

\subsection{Private coordinates}\label{private-coordinates}

Use the fixed frame \(Y,D\) with \(c=40,\ell=160\). For each \(j\) choose a rational \((b+f)\times\ell\) matrix \(X_j\) with

\[
X_j D X_j^t=P_j,\qquad X_j D Y^t=0.
\]

Indeed the orthogonal complement of the rows of \(Y\) modulo those rows is a split rational space with \(c\) hyperbolic pairs, by completing a hyperbolic basis in the split space. In those coordinates use \([A,B/2]\) for any rational rank factorization \(P_j=AB^t\), padded by zeros. Its Gram matrix is \((AB^t+BA^t)/2=P_j\). Lift back to the complement.

Use one private \(c\)-space per \(j\). For each column index \(l\) take the vector \(v_{jl}\) with original block \((X_j)_l\), private block \(y_l\) in position \(j\), and all others zero. Let \(W\) be spanned by their squares, in size \(a=b+f+cs\). Signed summation within each group gives exactly \(P_j\) in the original block. Any combination vanishing on all private diagonal blocks must be such a sum group by group, by the frame lemma. Thus the \(\ell s\) squares are independent and their span intersects the original block exactly in \(W_0\).

Set \(d=\ell s\) and \(n=d+1\). Then \(n\ge2a\) by the size bounds. On positive instances a solution square in the original block is a linear combination of all \(d\) squares with every coefficient nonzero. Adjoining it gives a circuit of \(n\) squares, meaning any \(n-1\) are independent with a unique full-support dependence.

On negative instances the only projective rank-one points in \(W\) are the \(d\) given ones, all reduced. Indeed a rank-one symmetric matrix is a square. Its vector has at most one nonzero private block by the zero cross blocks. If none, it would yield a solution. Otherwise normalize that block to \(y_l\) by the frame lemma. The coefficients there are the unit choice at \(l\) modulo the signed dependence, which contributes no mixed block. The mixed block therefore forces the original vector to equal \((X_j)_l\). For a tangent vector to the square cone, the other private components of the vector variation vanish by the cross blocks. The active private variation is proportional to \(y_l\) by reducedness there. Subtract a radial variation to make it zero. All private diagonal variations now vanish, so all mixed variations vanish by the signed dependence property. The original variation therefore vanishes too. This proves the tangent claim. Rank-one matrices in the symmetric subspace have the same local scheme as squares, since on a nonzero diagonal pivot the minors express the whole matrix by the pivot column and symmetry.

\subsection{Orthogonal degeneration and collision}\label{orthogonal-degeneration-and-collision}

On an \(n\)-space take a symmetric metric \(J\) pairing the first and last \(a\) coordinates in hyperbolic pairs and equal to the identity on the remaining middle space. Put each of the \(d\) basis squares in the upper right \(a\times a\) corner as an operator \(M_i\). These operators are \(J\)-self-adjoint with pairwise zero products.

On a positive instance absorb square roots of the dependence coefficients into the \(n\) circuit vectors. The resulting \(a\times n\) matrix \(V\) satisfies \(VV^t=0\). One can approximate it by full row rank matrices satisfying the same equation. Extend its row span to a totally isotropic \(a\)-plane, possible since \(2a\le n\), and perturb the rows within that plane. For such a full row rank matrix complete the rows to a square matrix \(R\) with \(RR^t=J\) using hyperbolic partners and an orthonormal complement. Its columns are \(J\)-orthonormal since \(J^{-1}=J\).

Scale the first, middle and last row blocks of \(R\) by \(t^{-1},1,t\) respectively, preserving \(J\). For each column \(u\) of this scaled matrix the operator \(t^2 u u^t J\) tends to the upper corner square of that column's original top block. These operators are simultaneously diagonal in the scaled orthogonal basis. Undo the nonzero dependence coefficients on the first \(d\) limits and use closedness under the row perturbation. This proves the asserted orthogonal approximation.

On a negative instance the \(n\)-space of matrices spanned by the identity and the \(M_i\) has exactly \(n-1\) projective rank-one points with zero projective tangent spaces. A nonzero identity coefficient gives an invertible matrix. At a corner pivot the minor using an unused middle diagonal index kills the identity coefficient scheme-theoretically, since both cross entries vanish. There is a middle index since \(n\) is odd and \(n\ge2a\). The preceding section now applies.

If the tuple were principal, the identity and approximating operators would stay independent and span the whole diagonal space in a varying basis. Take its \(n\) independent rank-one projectors and pass to projective limits. Two must collide. In an affine pivot chart normalize both representatives to have pivot one. Normalize their difference to unit norm and pass to a subsequence. The resulting nonzero direction lies in the limiting span, has zero pivot, and is tangent to the rank-one locus by subtracting the two minor equations and taking first differences. This contradicts the zero projective tangent calculation.

The construction has polynomial bit complexity. The large frame is constant, the rational factorizations use only elimination, and the square roots and perturbations occur only in existence proofs.

\subsubsection{The collision as a local calculation}\label{the-collision-as-a-local-calculation}

Here and below we use the following observation about varying subspaces. Suppose \(U_\nu\) has a basis converging term by term to a basis of \(U\). If \(z_\nu\in U_\nu\) converges, then its limit belongs to \(U\). Select rows giving an invertible minor of the limiting basis matrix. Reading those rows of \(z_\nu\) and multiplying by the inverse minor gives coefficients converging to finite limits. This also applies to differences multiplied by unbounded scalars, provided the resulting vectors converge.

In the projective chart for the collision, write the two representatives \(Z_\nu,Z'_\nu\) with entry \((i,j)\) equal to one. Let \(\delta_\nu\) be the norm of their difference and put \(H_\nu=(Z'_\nu-Z_\nu)/\delta_\nu\). They are distinct for each \(\nu\). Thus \(\delta_\nu>0\), it tends to zero and a subsequence of \(H_\nu\) converges to a unit vector \(H\). For any quadratic minor \(m\) we have exactly
\[
 0=\frac{m(Z_\nu+\delta_\nu H_\nu)-m(Z_\nu)}{\delta_\nu}
   = (dm)_{Z_\nu}(H_\nu)+\delta_\nu m(H_\nu).
\]
The second term tends to zero since the \(H_\nu\) are bounded. Therefore \(H\) lies in the kernel of all the linearized minors. Its pivot entry is zero, whereas the pivot of the common limit is one. It is not radial. The preceding observation puts \(H\) in the special matrix space. Thus it defines a nonzero tangent to precisely the projective intersection considered above.

There is no need to bound the norms of the original projectors. Their traces equal one but their entries in a degenerating eigenbasis can be arbitrarily large. The projective chart is chosen only after taking a common subsequence for all \(n\) lines. It is legitimate to normalize the two representatives by different scalars because all rank constraints are homogeneous. This is why the argument concerns the projective intersection and its tangent scheme.

\subsection{Which features of the Boolean encoding survive the lift?}

The decision step is related to the homogeneous feasibility reduction of Grenet, Koiran and Portier \cite[Lemma~1]{rdGKP}. Here one needs two simultaneous properties of the chosen quadratic presentation. Every solution must activate every basis coefficient, and every basis element must admit a bounded-size Gram lift. For the not-all-equal equation compare \cite[Lemma~6.4]{Ganz}. The splitting of occurrences controls the second requirement even when the shared false literal occurs arbitrarily often.

To see the effect on multiplicities, choose the first homogeneous variable as pivot and set it equal to one. The chain of square equations alone gives the coordinate ring
\[
 \mathbb C[z_2,\ldots,z_b]/(z_2^2-1,\ldots,z_b^2-1)
 \simeq \prod_{\epsilon\in\{1,-1\}^{b-1}}\mathbb C .
\]
There is no other projective chart to check outside this open set, because setting the first coordinate to zero forces all squares to vanish and the irrelevant ideal to be nilpotent. On the displayed product a path equation evaluates to zero or four, and a clause equation to zero or eight. Quotienting keeps just the factors where all equations vanish. In particular the use of squared differences introduces no infinitesimal variables on this Boolean section. This observation uses characteristic zero. It also shows why each active assignment has all upper triangular matrix entries equal to signs.

For a variable occurring \(k\) times the linking path adds \(k-1\) intermediates and \(2(k-1)\) edges. Each original occurrence touches at most two of those edges and just one clause. An intermediate never occurs in a clause. An unordered pair on a path edge contains an intermediate, while an unordered pair of positions in a clause contains none. Thus there is no overlap between these two kinds of mixed monomial. The two endpoints of a square-chain equation only contribute diagonal terms. A diagonal generator has rank at most \(1+2+2+1=6\) in the graph of the linearized constraints. A mixed generator has rank at most \(2+1=3\). Repeated occurrences of the same underlying literal cause no exception to these counts.

\subsubsection{Why orthogonal approximation is available}

The zero-sum dilation and collision arguments of \cite[Lemma~3.8, Lemma~4.2 and Proposition~4.3]{Ganz} concern rank-one matrices. Here each lifted generator is a symmetric square. In the positive direction this forces the two halves of the dilation to be dual with respect to a single fixed metric. The relevant completion of a totally isotropic frame over the complex numbers can also be found in \cite[Theorem~13]{rdKoiran}. Explicitly, given independent isotropic rows with pairwise zero pairings, choose dual rows by linear algebra. If their mutual Gram matrix is \(B\), subtract from the dual rows the linear combinations of the original rows with coefficient matrix \(B/2\). This makes their Gram matrix zero and preserves the dual pairings. The orthogonal complement of these pairs is nondegenerate and can be diagonalized and normalized over \(\mathbb C\).

To check the degeneration directly, decompose an unscaled column into three blocks \(x,y,z\) in order and set \(u=(t^{-1}x^t,y^t,tz^t)^t\), with the blocks stacked as columns. The scaled projector is
\[
 t^2 uu^tJ =
 \begin{pmatrix}
  t^2xz^t & txy^t & xx^t\\
  t^3yz^t & t^2yy^t & tyx^t\\
  t^4zz^t & t^3zy^t & t^2zx^t
 \end{pmatrix}.
\]
Its constant term is precisely the required corner. In the full orthogonal basis the unscaled projectors sum to the identity, so the constant terms sum to zero, as required by the absorbed dependence. If the initial isotropic row matrix is deficient, the limit in \(t\) is taken first for each fixed full-rank perturbation. This order avoids any uniform bound on the chosen dual rows.

For a tuple already consisting of complex symmetric matrices, simultaneous diagonalizability implies simultaneous orthogonal diagonalizability \cite[Theorem~11]{rdKoiran}. This exact assertion alone would not justify the passage from a sequence of unrestricted diagonalizable tuples to orthogonal approximants of a symmetric limit. The unrestricted sequence could leave the symmetric subspace. The construction above supplies orthogonal approximants explicitly on the positive instances, while the collision obstruction treats unrestricted approximants on the negative instances.

\section{Smoothings and diagonal extensions}\label{smoothings-and-diagonal-extensions}

Use complex bilinear forms. Write \(N=\dim E\), take \(d\ge5\), and put \(L=N+d+2\). For independent symmetric forms \(Q_0,\ldots,Q_d\) on \(E\) define a unital algebra

\[
A(Q)=\mathbb C\oplus E\oplus\mathbb C^{d+1},
\qquad xy=(Q_0(x,y),\ldots,Q_d(x,y))\quad(x,y\in E).
\]

The last summand kills the radical. Assume \(Q_0\) nondegenerate and define \(A_i\) by \(Q_0(A_i x,y)=Q_i(x,y)\) for \(1\le i\le d\). Complex limits suffice since the orbit of the split algebra is constructible.

\subsection{Affine configurations}\label{affine-configurations}

The algebra is smoothable if and only if the forms are a limit of lists

\[
Q_i=X\operatorname{diag}(w_i)X^t,\qquad
w_0,\ldots,w_d\text{ a basis of }\ker\binom{\mathbf{1}^t}{X},
\]

where the \(L\) columns of \(X\) are distinct points affinely spanning \(\mathbb C^N\) and quadratics together with affine functions interpolate all functions on them.

Indeed, in a smoothing take a basis of \(E\) as generators, lifted to the nearby split algebras. The unit, these generators and \(d+1\) chosen quadratic monomials are a basis at the special fibre and hence nearby. The values of the generators at the split points give \(X\). Functionals killing the affine part and dual to the chosen quadratic complement, followed by a fixed basis change to match the given output coordinates, give the weights. Products in this basis converge.

Conversely filter the point algebra by polynomial degree. Its associated graded algebra has precisely these products by evaluation against the weights. Multiply the affine generators by \(t\) and the quadratic basis elements by \(t^2\) and take structure constants in this basis as \(t\) tends to zero. Closedness gives the limit assertion.

\subsubsection{The two changes of basis}\label{the-two-changes-of-basis}

Let \(x_1,\ldots,x_N\) be the chosen lifts of a basis of the first graded piece. The map \(\operatorname{Sym}^2 E\to\mathbb C^{d+1}\) is surjective by independence of the product forms. Choose \(d+1\) monomials whose images form a basis. In a nearby split algebra take the actual unit, the \(x_i\) and these same products. If the old unit is denoted by \(u\), the actual unit is \(L_u^{-1}u\), where \(L_u\) is left multiplication in that algebra. Indeed \(L_u\) tends to the identity, and the unit satisfies the equation. These basis vectors converge to the chosen basis at the special product. Multiplying the quadratic part of this basis by one constant invertible matrix arranges that its limit is the original basis of the last graded piece.

In split coordinates the columns of the evaluation matrix are these \(L\) basis functions. The last \(d+1\) rows of its inverse are linear functionals on functions on the points. Their coordinate sums and first moments vanish, and they send the products \(x_i x_j\) to the last coordinates of these products in the chosen basis. Thus the weight formula reads off the exact coefficients which converge to the prescribed forms. The invertible evaluation matrix rules out repeated points, since those would give equal rows.

In the converse direction choose a quadratic complement dual to the weights. Give the basis elements degrees \(0,1,2\) according to their blocks. When a basis product of degrees \(i,j\) has a component in degree \(k\), the rescaled coefficient is multiplied by
\[
                              t^{i+j-k}.
\]
The only potentially negative exponents are eliminated by the filtration. Equality of degrees preserves the identity law and retains precisely the desired coefficients of products of two degree-one vectors. Every product of total degree greater than two tends to zero. This describes a family of split tables for nonzero \(t\) and computes its limiting table without choosing a smoothing ideal.

If the configurations themselves vary, the rate at which this last parameter must tend to zero may depend on the configuration. For the complex result one may first take the closure for each individual configuration and then pass to the limit inside that closed set. The split formal version below keeps track of the order of the parameters.

\subsection{From embedded points to a chart of ordered forms}

There are three choices in the configuration argument which are easy to conflate. A basis of the algebra fixes the multiplication table. A list of generators gives an embedding of its spectrum in affine space. A basis of the annihilator of the affine functions fixes the ordered list of forms. Poonen's scheme of based algebras makes the first two choices precise \cite[Propositions 1.1 and 4.1, Theorem 6.3]{rcPoonen}. The locus of generating lists is open over the scheme of based algebras, and the split orbit over $\mathbb C$ is the homogeneous space $\mathrm{GL}_L/\mathfrak S_L$. In the coordinates here one can recover the unit on the open set used in the proof, so keeping it as an extra coordinate on unital tables gives the same local chart.

The relation with the associated graded construction in \cite[Propositions 3.1 and 3.2]{EV} can be made explicit. For a configuration with an affine basis among its points, apply an affine change of generators and order the points so that they are
\[
        0,\quad u_1,\ldots,u_N,\quad
        p^{(0)},\ldots,p^{(d)} ,
\]
where $u_i$ are coordinate vectors. For $p=p^{(j)}$ take the relation whose coefficients on the final $d+1$ points form the $j$th coordinate vector. Its coefficients on the first $N+1$ points are
\[
                  \sum_{i=1}^N p_i-1,\quad -p_1,\ldots,-p_N ,
\]
where $p_i$ in this display denotes a coordinate of $p$. Applying this relation to the homogeneous quadratics gives
\[
                         pp^t-\operatorname{diag}(p).
\]
Indeed translation of all points by the same vector changes a homogeneous quadratic evaluation only by an affine evaluation, which is killed by the relation. A linear change of generators acts by congruence. Thus, up to conventions for the signs and the pairing with quadrics, the resulting span is the familiar degree-two inverse system. Pairing the product with a functional on the last graded piece gives precisely such a quadric. Throughout this calculation a mixed coefficient in a quadratic polynomial is twice the corresponding off-diagonal entry in its symmetric matrix.

These particular relations are usually unsuitable for division by the leading weights. For $d>0$ each is zero at all the other extra points. Let $W$ have these relations as rows. Keeping the affine point configuration fixed, the ordered lists of weights are $CW$ for $C\in\mathrm{GL}_{d+1}$. If each column of $W$ is nonzero, the bad first rows of $C$ form a finite union of proper hyperplanes. The column condition is equivalent to retaining affine span after deleting each single point. It can be obtained by perturbing the configuration, keeping the designated affine basis and interpolation minor. The perturbation can be arbitrarily small since the failure for any specified deletion is a proper algebraic condition. The explicit formula for $W$ varies regularly in this chart. We may therefore perturb $C$ arbitrarily little as well. In particular one can preserve convergence to a specified \emph{ordered} list, by requiring the error in that list at the $\nu$th approximation to be less than $1/\nu$. A bound on the condition numbers of the changing coordinate systems is unnecessary.

The relation with the commuting-matrix construction of \cite[Example 3.3 and Lemma 3.4]{rcJS} also has a useful limit. For the regular representation of a quotient algebra the vector $1$ is cyclic under multiplication by a generating set. In the enlarged space below the vector $h$ will vanish on the entire summand carrying the input tuple. Its orbit under the enlarged operators stays in the auxiliary summand, so cyclicity there would discard precisely the data we intend to recover. This explains the need to pass through the quotient by the isotropic line before studying the extension.

\subsection{Keeping the constant vector}\label{keeping-the-constant-vector}

Take every entry of \(w_0\) nonzero. This is permissible by density. Full-row-rank affine matrices with first row ones form an irreducible open parameter space, and choices of kernel bases form a locally trivial frame bundle there. Each coordinate can be nonzero on a relation since generically deleting any point leaves affine span unchanged. Interpolation and nondegeneracy of \(Q_0\) are open.

Equip \(\mathbb C^L\) with the diagonal form of weights \(w_0\). Let \(h=\mathbf{1}\) and let \(D_i\) be diagonal with entries \(w_i/w_0\) taken coordinatewise. Put \(e_i=D_i h\). Then

\[
(h,h)=(h,e_i)=0,\qquad G_{ij}=(e_i,e_j).
\]

The rows of \(X\) identify \(E\) with \(\langle h,e_1,\ldots,e_d\rangle^\perp/\langle h\rangle\). Indeed the rows are orthogonal to these vectors and independent modulo \(h\), and dimensions agree. The induced form is \(Q_0\). Thus the orthogonal complement before quotient has radical exactly \(\mathbb C h\), so its perpendicular has the same radical and \(G\) is invertible. Pairing lifts after applying \(D_i\) induces \(Q_i\), independently of adding multiples of \(h\) to either lift. When \(Q_0\) varies towards a nondegenerate limit we can identify forms by changes tending to the identity using a local square root of the relative self-adjoint operator.

Conversely suppose the ambient form is nondegenerate, the \(D_i\) are diagonal in a common orthogonal basis, \(h\) has all coordinates nonzero, the displayed orthogonality conditions hold and \(G\) is invertible. Divide the coordinates of lifts of a quotient basis componentwise by those of \(h\) to obtain the rows of \(X\). Use as \(w_0\) the diagonal form entries times the squares of the coordinates of \(h\), and as \(w_i\) their products with the entries of \(D_i\). The affine matrix has full row rank and these weights are a basis of its kernel. If the induced forms are independent, quadratic evaluation surjects modulo affine functions by duality. This implies distinctness as well as interpolation. The algebra of the induced forms is therefore smoothable.

\subsection{Normal form}\label{normal-form}

Write \(F\) for the span of the \(e_i\) with metric \(G\). Choose an isotropic \(f\) perpendicular to \(F\) with \((h,f)=1\), subtracting a multiple of \(h\) to annul its norm. Lift \(E\) perpendicular to \(h,f,F\). Relative to this splitting the commuting self-adjoint operators have the form

\[
\begin{aligned}
D_i h &=e_i,\\
D_i e_j &= B_{ij}+H_{ij}+G_{ij}f+b_{ij}h,\\
D_i x &= A_i x+B_i^*x+(r_i,x)h\qquad(x\in E),\\
D_i f &= r_i+b_i+c_i h .
\end{aligned}
\]

Here \(B_i:F\to E\) sends \(e_j\) to \(B_{ij}\), star means adjoint, \(r_i\in E\), and \(H_{ij},b_i\in F\). The arrays \(B_{ij},b_{ij}=(b_i,e_j)\) are symmetric, and \((H_{ij},e_k)\) is fully symmetric by commutation on \(h\) and self-adjointness.

Replacing \(f\) by \(f+v-(v,v)h/2\) for \(v\in E\) changes the lifts of \(x\) to \(x-(x,v)h\). Hence the new \(B_{ij}\) in quotient coordinates is \(B_{ij}-G_{ij}v\). Choose \(v\) uniquely to obtain

\[
\sum_{ij}G^{ij} B_{ij}=0,
\]

where superscripts denote inverse entries. Scaling \(h,e_i\) together by \(a\ne0\) and \(f\) by \(a^{-1}\) multiplies \(G\) by \(a^2\) and \(B\) by \(a\). This freedom will be used in recovery.

\section{Recovering a commuting extension through a limit}\label{recovering-a-commuting-extension-through-a-limit}

Use the normal form with \(d\ge5\). Call it saturated when the map \(B \colon \operatorname{Sym}^2 F\to E\) given by \(e_i e_j\mapsto B_{ij}\) has rank \(q=d(d+1)/2-1\). Its kernel is then exactly the inverse metric line by trace normalization.

\begin{theorem}[Reconstruction]\label{thm5}
 Suppose a list \(A_i\) admits a saturated commuting self-adjoint extension of the displayed normal form. If the associated algebra is smoothable, that very extension is a limit of simultaneously diagonalizable tuples.

\end{theorem}

The proof is local at the specified extension. No nondegeneracy of the metric on the image of \(B\) is needed.

\subsection{The commutator model}\label{the-commutator-model}

Identify skew-adjoint endomorphisms of \(E\) with bivectors by raising the input index with \(Q_0\). Use \(u\wedge v=uv^t-vu^t\) in matrix coordinates. Taking the \(E\) block of commutation gives the bivectors

\[
C_{ij}=(A_j A_i-A_i A_j)Q_0^{-1}
=\sum_{ab}G^{ab} B_{ia}\wedge B_{jb}.
\]

Put \(U_G=\ker(G \colon \operatorname{Sym}^2 F\to\mathbb C)\), where \(G\) contracts two indices. On this space form the model bivectors

\[
c_{ij}=\sum_{ab}G^{ab}(e_i e_a)\wedge(e_j e_b).
\]

Products here denote symmetrized tensors with averaging. Contraction against \(G\) gives zero by symmetry, so these bivectors do lie on \(U_G\). In a \(G\)-orthonormal basis identify \(U_G\) with traceless symmetric matrices. With the Frobenius pairing \(\operatorname{tr}(XY)\), the map \(c_{ij}\) acts as half the commutator action of \(K_{ij}=E_{ij}-E_{ji}\), by multiplying out the two symmetrized products. Write \(H_0\) for twice this pairing, transported by the metric in arbitrary coordinates. Then \(c_{ij}H_0\) is the full rotation action.

The images of the model bivectors span \(U_G\). Indeed a traceless symmetric matrix commuting with every rotation generator is zero, as seen by comparing its entries, and the action is skew for the pairing. Thus in the saturated case the common span \(U\) of the images of \(C_{ij}\) equals \(B(U_G)\), of dimension \(q\). In any extension the dimension is at most \(q\). Along the diagonal extensions supplied by smoothability the dimension must eventually equal \(q\) by an open minor. Their spaces \(U\) converge in local basis charts. Regard each \(C_{ij}\) as a bivector on this space, without using a restricted metric.

\subsubsection{Signs, duals and the rank bound}\label{signs-duals-and-the-rank-bound}

Here are the coordinate details. In the \(E\) component of \(D_iD_jx\) the terms are \(A_iA_jx\) and \(B_i B_j^*x\). The possible term through \(h\) lands in \(F\). In matrices \(B_j^*=G^{-1}B_j^tQ_0\), whence subtraction of the reversed equation gives
\[
 (A_jA_i-A_iA_j)Q_0^{-1}
 =B_iG^{-1}B_j^t-B_jG^{-1}B_i^t.
\]
The right multiplication by \(Q_0^{-1}\) is important. Without it the entries would be those of an endomorphism, and restricting both indices to the image would require an unjustified identification with its dual.

Regard the index space as a fixed vector space with ordered basis, even when the metric varies. Write \(\gamma=\sum G^{ab}e_a e_b\). Its contraction is \(d\). Consequently
\[
 \operatorname{Sym}^2 F=U_G\oplus\mathbb C\gamma,\qquad
 \pi_G(z)=z-\frac{\operatorname{tr}_G z}{d}\gamma .
\]
Contraction of the first factor of the model bivector gives
\(\sum G^{ab}(G_{ia}e_je_b-G_{jb}e_i e_a)=e_j e_i-e_i e_j=0\).
The same holds on the second factor by skew symmetry. The map \(B\) kills \(\gamma\), so the commutator factors as
\[
 C_{ij}=T c_{ij}T^t,\qquad T=B|_{U_G}.
\]
At this stage \(T\) may have a kernel. In particular the upper bound on the simultaneous column rank of the \(C_{ij}\) does not require any general-position assumption about the points.

In orthonormal coordinates put \(F_{ia}=(E_{ia}+E_{ai})/2\), including \(F_{ii}=E_{ii}\). For symmetric \(X\) the Frobenius product with \(F_{ia}\) equals \(X_{ia}\). Hence contraction on the right gives
\[
 \sum_a(F_{ia}X_{ja}-F_{ja}X_{ia})
 =\tfrac12\big(K_{ij}X-XK_{ij}\big).
\]
For \(i\ne j\) the diagonal entries of a matrix commuting with \(K_{ij}\) agree at \(i,j\), and all its entries connecting that pair to an outside index vanish. Varying the pair leaves only scalars. Intersecting with trace zero gives zero, which proves the common image assertion by duality. When \(T\) is injective its transpose surjects onto \(U_G^*\), so passage to the compressed bivectors loses none of this common image.

\subsubsection{A chart without an orthogonal projection}\label{a-chart-without-an-orthogonal-projection}

Concatenate all the \(C_{ij}\) with \(i<j\) and choose \(q\) independent columns at the specified point. Call that rectangular matrix \(R\). Let \(J\) select \(q\) rows such that \(JR\) is invertible. On the open set of this minor put
\[
         L_R=(JR)^{-1}J,\qquad \widehat C_{ij}=L_R C_{ij}L_R^t.
\]
Whenever the total rank is at most \(q\), \(RL_R\) acts as the identity on every image. Transposing the skew matrices gives the corresponding row statement. Thus
\(C_{ij}=R\widehat C_{ij}R^t\).
The coordinates \(\widehat C_{ij}\) vary regularly, even if \(R^t Q_0 R\) has zero determinant. The equations in the next step use these coordinates. If a nearby arbitrary list has larger commutator rank, these same formulas still define candidate coordinates, with no equality asserted for reconstruction on that larger set.

\subsection{Recovering the metric}\label{recovering-the-metric}

Solve the homogeneous linear equations in a symmetric form \(P\) on \(U\) and a symmetric matrix \(g\) on the index space

\[
C_{ij}P C_{kl}-C_{kl}P C_{ij}
=g_{jk}C_{il}-g_{ik}C_{jl}-g_{jl}C_{ik}+g_{il}C_{jk}.
\]

There is a solution given by \(g=G\) and \(P\) the transport of \(H_0\) by \(B|_{U_G}\), by the rotation bracket. We prove that the solution space is a line. Change coordinates to the model with \(G=I\) and identify duals by the Frobenius pairing. Common factors of two are handled by writing \(P=2P'\) so the equations use the full rotation operators and \(P'\).

If \(g=0\), write \(X,Y\) for any two rotation actions. Then \(Y P' Xv=0\) whenever \(Yv=0\). For distinct \(i,k,j\), take \(v=E_{kk}-I/d\) and \(X\) the action of \(K_{ik}\). Then \(Xv=S_{ik}=E_{ik}+E_{ki}\). Taking \(Y\) from \(K_{ij}\) gives \(Y P' S_{ik}=0\). Interchanging \(i,k\) gives the analogous vanishing for \(K_{kj}\). These generators for all \(j\) outside the pair generate the full rotation algebra by brackets. Hence \(P'S_{ik}=0\). Rotating the basis also gives the diagonal differences, so \(P'=0\).

For a general solution average it under simultaneous coordinate sign changes. This retains the diagonal of \(g\) and makes \(g\) diagonal. The averaged \(P'\) acts by a scalar \(p_{jl}\) on each \(S_{jl}\) because the sign characters are distinct and nontrivial. Apply the equation for the pairs \(ij,jk\) to \(S_{il}\) with four distinct indices. The \(jk\) action kills \(S_{il}\), the \(ij\) action sends it to \(-S_{jl}\), and the \(jk\) action sends \(S_{jl}\) to \(-S_{kl}\). Hence \(p_{jl}=g_{jj}\). Interchanging \(j,l\) shows all diagonal entries of the original \(g\) equal. The argument works in every orthonormal basis by multilinearity, so rotations through 45 degrees show every off-diagonal entry vanishes. Subtracting a multiple of the model solution finishes the proof.

Consequently the solution line varies continuously along the approximants by a nonzero minor. Normalize one nonzero entry of \(G\) to its limiting value. This is achieved by scaling \(h\) as in the normal form.

\subsubsection{Covariance of the bracket equations}\label{covariance-of-the-bracket-equations}

To verify the right side of the metric system in an arbitrary basis, define \(K(u,v)w=uG(v,w)-vG(u,w)\). It is skew for \(G\). For each \(G\)-skew \(Z\) one has
\[
 [Z,K(u,v)]=K(Zu,v)+K(u,Zv).
\]
This follows by expanding on \(w\) and moving \(Z\) across the pairing with a minus sign. Substitute \(Z=K(e_i,e_j)\), \(u=e_k\), \(v=e_l\). The four terms give the four indicated entries of \(G\) with exactly the displayed signs. Passing to the induced representation on the symmetric square preserves brackets. Multiply that bracket identity on the right by the inverse of \(H_0\) on the traceless subspace and transport by \(T\). This proves existence of the solution even though \(P\) is a form constructed from \(T\) rather than the ambient restricted form.

The averaging in the uniqueness proof is used only to identify the diagonal of \(g\). In particular averaging need not be injective on all candidate solutions. In the averaged equation the coefficient of \(S_{kl}\) on the left applied to \(S_{il}\) is \(-p_{jl}\), while on the right it is \(-g_{jj}\). This is because the only surviving bracket is the action of \(K_{ik}\) multiplied by \(g_{jj}\). Applying the same test after any orthogonal basis change proves equality of all diagonal entries in that basis. For a fixed pair the two new diagonal values in the sum and difference directions are
\[
        \frac{g_{ii}+g_{jj}}{2}+g_{ij},
        \quad \frac{g_{ii}+g_{jj}}{2}-g_{ij}.
\]
Their equality kills the off-diagonal entry without averaging it. The already proved zero-kernel statement for \(g=0\) then controls the original, unaveraged \(P\).

\subsubsection{Why the normalized solution cannot escape}\label{why-the-normalized-solution-cannot-escape}

If the unknown vector has size \(m\), choose a coordinate nonzero on the solution line and prescribe its special value. The other \(m-1\) columns of the system matrix are independent. Otherwise a kernel vector with the chosen coordinate zero would exist. Select \(m-1\) rows giving an invertible minor on these columns. This square subsystem, with the prescribed term moved to the right, defines a regular function even on nearby inputs for which the entire system might be inconsistent. On actual nearby extensions the homogeneous system has a nonzero solution, and the minor ensures that it can be normalized. Thus it agrees with the candidate. This argument needs no boundedness of the original choice of \(h\).

Here the fixed coordinate can be chosen among the entries of \(g\). To realize the normalization on a complex diagonal extension multiply \(h\) by either square root of the required nonzero ratio. This changes the basis of \(F\) at the same time. Contraction and trace subtraction use the rescaled Gram matrix. In particular the trace condition remains zero.

\subsection{Recovering the traceless columns}\label{recovering-the-traceless-columns}

The isomorphism \(T=B|_{U_G}\) satisfies

\[
(C_{ij}P)T=T(c_{ij}H_0),\qquad C_{ij}=T c_{ij}T^t.
\]

The first system alone determines a line. Indeed an endomorphism commuting with the rotation actions commutes with plane rotations by exponentiation. Even sign changes distinguish all off-diagonal lines for \(d\ge5\), and signed permutations of determinant one carry them to one another. Thus the endomorphism acts by the same scalar on all these lines. Plane rotations also span the diagonal differences from them. This proves the assertion since one intertwining isomorphism already exists.

Use local bases of \(U_G\) and \(U\) and normalize a nonzero entry of the intertwiner. Its line varies continuously by the same minor argument. The second equation determines the remaining scale up to sign by a nonzero bivector entry. Choose the square root near the specified limiting value, using the remaining sign of \(h\). Extend \(T\) by zero on the inverse metric line. This recovers all \(B_{ij}\) continuously along the approximants.

\subsubsection{Fixing the remaining sign}\label{fixing-the-remaining-sign}

On the subgroup of diagonal sign changes of determinant one, two characters given by products over pairs coincide only when the pairs agree or are complementary. Indeed a nonempty proper symmetric difference is detected by changing one sign inside it and one outside it. Complementarity requires \(d=4\). Each pair gives a nontrivial character, distinct from the character on diagonal matrices. Signed permutations of determinant one arise from quarter turns and even sign changes. A turn through \(\pi/4\) takes an off-diagonal basis element to a diagonal difference up to sign. This explains the dimension restriction in the commutant argument.

Use the projection \(\pi_G\) on fixed basis tensors, choosing \(q\) projected tensors independent at the limit. This gives a regular frame of \(U_G\). On the image side use \(R\) as above. Write \(T_0\) for the solution of the intertwining equations with one entry normalized to one. If the actual matrix is \(\rho T_0\), choose an entry \((a,b)\) and a pair \((i,j)\) with nonzero denominator at the limit. Then
\[
 \rho^2=\frac{(\widehat C_{ij})_{ab}}{(T_0c_{ij}T_0^t)_{ab}} .
\]
Both entries are nonzero there. The ratio has a holomorphic square root with either prescribed value at the base point. Negating \(h\) also negates \(e_i\) and \(f\), preserving the metric normalization and negating \(B\) in the fixed index coordinates. Thus one can match the selected branch on each approximant individually. No global choice along a loop is needed.

The recovered map on the entire symmetric square is \(R(\rho T_0)\pi_G\), with coordinates of \(\pi_G\) taken in the projected frame. This recovers the diagonal columns too. Omitting trace subtraction would leave an undetermined translation in those columns.

\subsection{The remaining coefficients}\label{the-remaining-coefficients}

The \(E\) component of commutation on \(e_k\) gives

\[
A_i B_{jk}-A_j B_{ik}+ B_i H_{jk}-B_j H_{ik}
+G_{jk}r_i-G_{ik}r_j=0.
\]

This linear system in the symmetric cubic \(H\) and the \(r_i\) is injective on differences of solutions. Work with \(G=I\). For distinct indices a homogeneous solution satisfies \(B_i H_{jk}=B_j H_{ik}\). The two images intersect only on the line of \(B_{ij}\), since the kernel of \(B\) is the identity line and a diagonal position outside \(i,j\) rules out a nonzero identity multiple. Each \(B_i\) is injective for the same reason. Thus \(H_{jk}\) is a multiple of \(e_j\) and, by interchanging \(j,k\), of \(e_k\). Hence it vanishes for \(j\ne k\). This holds in every orthonormal basis. Full symmetry first leaves only pure diagonal entries, then a plane rotation forces these to vanish too. Taking \(j=k\ne i\) gives \(r_i=0\).

The \(F\) component on \(e_k\) now has only \(b\) unknown. Its homogeneous equation is

\[
b_{jk}e_i+G_{jk}b_i-b_{ik}e_j-G_{ik}b_j=0.
\]

Contracting the output with the index \(i\) gives \((d-2)b_{jk}+G_{jk}\operatorname{tr}_G b=0\), whose trace forces \(b=0\). Finally the \(F\) component on \(f\) has homogeneous equation \(c_j e_i-c_i e_j=0\), also injective.

All these linear systems have actual solutions on the approximants. Nonzero full-column minors at the limit force convergence to the specified coefficients. Thus after changes of basis the simultaneously diagonalizable extensions converge in every block to the given extension, as claimed.

\subsubsection{Checking the last systems}\label{checking-the-last-systems}

Write \(H_i e_j=H_{ij}\). The \(F\) projection of \(D_iD_j e_k\) gives
\[
 B_i^* B_{jk}+ H_i H_{jk}+G_{jk} b_i+b_{jk}e_i .
\]
The first term comes from the \(E\) component, the second from \(F\) and the last two from the isotropic pair. Thus after the cubic and \(r\) have been found only the terms involving \(b\) are unknown. In orthonormal coordinates the contraction above gives respectively \(d b_{jk}\), \(\delta_{jk}\sum_i b_{ii}\), \(-b_{jk}\) and \(-b_{jk}\) from the four homogeneous terms. A further trace has coefficient \(2d-2\). Both it and \(d-2\) are nonzero. Likewise the \(F\) projection of \(D_iD_j f\) is
\[
              B_i^*r_j+H_i b_j+c_j e_i .
\]
For \(i\ne j\) the vectors \(e_i,e_j\) are independent, proving the last uniqueness assertion.

One detail of the cubic calculation is useful. Once \(H_{jk}=0\) whenever \(j\ne k\), symmetry puts \(H_{jj}\) on the \(j\)th line. In the rotated orthonormal pair \(u=(e_j+e_k)/\sqrt2\), \(v=(e_j-e_k)/\sqrt2\), the same calculation gives
\[
             0=H(u,v)=(H_{jj}-H_{kk})/2 .
\]
The two vectors on distinct lines must both vanish. This uses the full kernel description of \(B\), independent of how the image meets its orthogonal complement.

\subsubsection{Scope of the reconstruction}\label{scope-of-the-reconstruction}

Start with the specified trace-normalized extension. For a smoothing pass to interpolating configurations with nonzero leading weights. The leading form can be held fixed by the local metric identification. The common-image minor works for all sufficiently late terms. Apply the normalized systems, the local square root and the final three full-column solves in that order. At each stage the actual extension supplies consistency, and the limiting minor identifies its coordinates with the selected ones. The assembled matrices therefore converge in the fixed model space
\[
                    \mathbb C h\oplus F\oplus E\oplus\mathbb C f .
\]
Their Gram matrices converge as well. If desired one can turn the approximants into orthogonally diagonalizable tuples for the limiting metric by conjugacies tending to the identity.

This is a local lifting statement at a saturated extension. Solving a square subsystem away from the image of configurations need not solve the remaining equations. The existence of holomorphic candidate functions there will be used to construct functions vanishing on a reduced locus.

\subsection{How much does a single commutator see?}

For arbitrary commuting extensions of size $r$ of $N\times N$ matrices, the upper-left block of the commutation identity gives
\[
                   \operatorname{rank}[A_i,A_j]\le 2(r-N).
\]
This is the dimension bound of Degani, Schiff and Tannor \cite[Theorem 2]{rcDST}. Their Theorem 3 describes a change of basis on the complementary space. Koiran \cite[Lemma 3 and Theorem 1]{K} uses equality in the rank bound together with dimensions of sums of pairs of images to establish essential uniqueness for triples. It is informative to compute these ranks in our model.

\begin{proposition}
At a saturated extension, in a $G$-orthonormal basis of the index space, each commutator of two distinct compressed operators has rank $2d-2$. The span of the images of the commutators for the pairs $(i,j)$ and $(i,k)$ with distinct indices has dimension $3d-4$. In any basis every individual commutator of two linear combinations has rank at most $2d-2$.
\end{proposition}

\begin{proof}
Under the common injective map $T$ the image of a model bivector maps onto the image of the corresponding compressed bivector, because $T^t$ is surjective. Multiplying on the right by an invertible form leaves the image unchanged. It suffices to compute the images of $X\mapsto[K_{ij},X]$ on traceless symmetric matrices.

Write $S_{ab}=E_{ab}+E_{ba}$ for $a\ne b$. For the pair $(i,j)$ the image has basis
\[
 E_{ii}-E_{jj},\quad S_{ij},\quad
        S_{ia},S_{ja}\quad(a\notin\{i,j\}).
\]
On the plane spanned by the first two matrices the commutator interchanges the two lines with nonzero coefficients. It interchanges the two lines for each outside index as well. All symmetric entries with both indices outside the pair commute with $K_{ij}$, as does a scalar on the pair. This gives $2+2(d-2)$ directions. For the two pairs in the statement, the diagonal differences are independent. The off-diagonal lines that occur in the union correspond to all edges incident to the three-element set $\{i,j,k\}$, of which there are $3+3(d-3)$. Adding the diagonal directions gives the second formula.

For two arbitrary vectors of coefficients $u,v$, the Gram determinant of their plane is nonzero on a dense open set. There they can be changed into an orthonormal pair by an invertible two by two change of basis. The commutator is multiplied by its determinant. The upper bound extends to all pairs because it is expressed by the vanishing of minors.
\end{proof}

Here $r=L=N+d+2$. The ranks required in the cited triple criterion are $2d+4$ and $3d+6$. In particular even a change of operator coordinates cannot give the required individual rank. For $d=5$, the individual rank is eight and the two-image dimension is eleven, while the full family of images spans fourteen dimensions. The last number is the dimension that controls the chart in this proof. The reconstruction uses the rotation brackets on this common space together with the symmetric normal form. It asserts no uniqueness for arbitrary commuting extensions of the same size.

\section{From self-adjoint tuples to ordinary smoothability}\label{from-self-adjoint-tuples-to-ordinary-smoothability}

Let \(M_1,\ldots,M_d\) be commuting operators self-adjoint for a fixed nondegenerate symmetric form on a space \(W\), with \(d\ge5\), and suppose all \(M_i\) are nilpotent. A tuple is called principal if it is a limit of simultaneously diagonalizable tuples. We construct an ordinary finite local algebra with two implications.

\begin{itemize}
\tightlist
\item
  If the tuple is a limit of tuples diagonal in orthogonal bases for the fixed form, the algebra is smoothable.
\item
  If the algebra is smoothable, the tuple is principal.
\end{itemize}

The two hypotheses on tuples suffice on the hard family. No ideal of the algebra is specified or constrained.

\subsection{A fixed auxiliary configuration}\label{a-fixed-auxiliary-configuration}

Take nodes \(p\) in \(\mathbb Q^d\) consisting of two disjoint translates of

\[
0,\quad u_i,\quad 2u_i,\quad u_i+u_j\ (i<j)
\]

where the \(u_i\) are standard vectors. Use translations by the all-ones vector times 3 and 7. Each set interpolates polynomials of degree at most two by successive evaluation of constant, linear and square coefficients, then the mixed coefficients. No node is zero.

Choose nonzero rational weights \(\lambda_p\) satisfying

\[
\sum_p\lambda_p=0,\qquad \sum_p\lambda_p p=0,\qquad
\sum_p\lambda_p pp^t=I_d.
\]

Indeed the moment map on either set alone is invertible, so no coordinate is forced to be zero. One can choose free coordinates successively, avoiding a value whenever a nonzero affine expression for a weight would become identically zero in the remaining variables. At most the number of nodes many values are forbidden at each step. This takes polynomial bit complexity by rational linear algebra with polynomially bounded free integers.

Use the diagonal space of functions on the nodes with form weighted by \(\lambda_p\), operators of multiplication by \(p_i\), and \(h=1\). Add \(W\) orthogonally with operators \(M_i\) and zero component of \(h\). This gives a commuting extension with \(G=I\). Take \(E\) and the induced \(Q_i\) as in the configuration criterion. They are rational for rational input forms and operators, via quotient bases and ordinary elimination.

The extension is saturated. Indeed a combination of \(B_{ij}\) vanishing for a trace-free coefficient matrix means that the corresponding quadratic function of \(p\) lies in the span of \(h,e_i,f\) by the splitting. Its pairing with \(h\) is the trace, so the \(f\) coefficient vanishes. Interpolation then forces the homogeneous quadratic to vanish identically. This proves injectivity on traceless tensors. The forms \(Q_i\) including \(Q_0\) are independent. Otherwise some nontrivial combination of the \(A_i\) would be scalar, giving a zero commutator with every \(A_j\). In the saturated bivector model of the reconstruction argument the corresponding rotation against any independent index vector acts nontrivially on traceless symmetric matrices. Indeed a skew matrix commuting with all traceless diagonal matrices is zero.

\subsubsection{An interpolation formula and a saturation check}\label{an-interpolation-formula-and-a-saturation-check}

Write \(p=t+z\) for either translation \(t\). If a polynomial \(g\) of degree at most two is evaluated at \(t+z\), expand it as
\[
       g(t+z)=a+\sum_i l_i z_i+\sum_i c_i z_i^2+
                         \sum_{i<j}c_{ij}z_i z_j .
\]
The value at \(t\) gives \(a\). The difference
\(g(t+2u_i)-2g(t+u_i)+g(t)\) gives \(2c_i\), and \(l_i\) follows by subtracting \(a+c_i\) at the first step. Finally
\[
 c_{ij}=g(t+u_i+u_j)-g(t+u_i)-g(t+u_j)+g(t).
\]
Thus the evaluation matrix is invertible in every dimension over the rationals. Its transpose is the moment map with the mixed products taken once. Specifying second moment \(I\) means specifying the functional that takes this polynomial to \(\sum c_i\). For one translate alone its weights are \(d/2\) at the origin of the translated set, \(-1\) at each first step, \(1/2\) at each second step and zero at all mixed nodes. This formula explains both the moment equations and the use of redundancy. Some of these explicit weights vanish. With a second complete set one can prescribe a single weight on either set arbitrarily and solve the moment equations on the other. Hence none of the coordinate hyperplanes contains the affine solution space.

For a direct check of saturation let \(T\) be symmetric with trace zero. The vector \(\sum T_{ij}D_iD_j h\) has node values \(p^tTp\) and vanishes on the original tuple summand. If the compression to \(E\) vanishes, its expression in the normal form has no \(E\) component. Its pairing with \(h\) is
\[
                  \sum T_{ij}(e_i,e_j)=\operatorname{tr}T=0 .
\]
Therefore it has no \(f\) component either. Its auxiliary values must agree with an affine function \(a+\sum b_i p_i\). The interpolation formula applied to their difference gives \(T=0\). In particular the argument is unaffected by altering the choice of \(f\) in the trace normalization. Such an alteration changes the \(E\) projection by a vector times \(\operatorname{tr}T\).

Finally if \(\sum\alpha_i A_i\) is scalar with \(\alpha\ne0\), choose \(\beta\) linearly independent of \(\alpha\). The commutator of these two combinations vanishes. On the model this would annihilate the action of \(\alpha\beta^t-\beta\alpha^t\) on all traceless symmetric matrices. Choose a traceless diagonal matrix with pairwise distinct diagonal entries. Any matrix commuting with it must be diagonal. A diagonal skew-symmetric matrix is zero, contradicting independence. This proves the asserted independence including the leading form.

\subsection{Necessity}\label{necessity}

If the algebra is smoothable, the recovery theorem makes the full extension principal. Its restriction to \(W\) is principal as well. In the first operator the eigenvalue zero belongs only to \(W\) since all first node coordinates are positive. Take a small circle separating zero from these coordinates. The spectral projectors given by integrating the resolvent around the circle converge to the projector onto \(W\) by continuity of inversion on the contour. They commute with all operators in each tuple. Their images have fixed dimension eventually, and projection onto \(W\) identifies them with \(W\) by isomorphisms approaching the limiting identification. The restrictions remain simultaneously diagonalizable because the projectors select common eigenvectors. Their limit is the desired tuple.

\subsection{Sufficiency}\label{sufficiency}

First let the added operators be diagonal in an orthogonal basis. The construction of the quotient space uses only the auxiliary \(h,e_i\) and the fixed form, hence varies continuously in the added operators. Give \(h\) a component \(t\) on every added basis vector. Adjust the auxiliary weights on \(d+1\) affinely independent nodes to keep \((h,h)=(h,D_i h)=0\) for all \(i\). These adjustments tend to zero, by the invertible affine evaluation matrix. The Gram matrix tends to \(I\), and every auxiliary weight stays nonzero for small \(t\). The orthogonal quotient and its forms converge in local bases, for example by projecting fixed lifts along a continuously chosen hyperbolic pair and the \(e_i\). Whenever the limiting forms are independent this persists nearby. The converse configuration argument therefore gives smoothable algebras tending to the desired one. For a limit of orthogonally diagonal tuples apply this first to sufficiently close tuples, where independence persists, then use closedness once more.

All dimensions are polynomial. If the node count is \(a\) the output length is \(a+\dim W\). The input to smoothability is just its multiplication table.

\subsection{A fixed spectral chart for both implications}

For use in the later discussion of local equations, we describe the spectral step as a map defined even on nearby tuples that fail to commute. The construction is the finite-dimensional contour projection of \cite[Chapter II, \S1.4, equation (1.16)]{rcKato}. Denote the full tuple at the constructed extension in its original space by $D^0$. Write $\iota:W\to\mathbb C^L$ and $\pi:\mathbb C^L\to W$ for the original inclusion and projection. For an arbitrary nearby list $Z$ define
\[
   P(Z)=\frac{1}{2\pi\mathrm{i}}\int_{|z|=1}
                      (zI-Z_1)^{-1}\,dz
\]
with positive orientation. The circle separates the node coordinates, all at least three, from the zero eigenvalue of the nilpotent block. Set
\[
       c=\max_{|z|=1}\left\|(zI-D_1^0)^{-1}\right\|.
\]
If $\|Z_1-D_1^0\|<1/(2c)$, the Neumann series converges uniformly on the circle. The resolvent identity gives
\[
        \|P(Z)-\iota\pi\|\le 2c^2\|Z_1-D_1^0\|.
\]
In particular this is a holomorphic map of the matrix entries. The Jordan block formula for the resolvent integrates to the identity on a block inside the circle and to zero on one outside. This proves idempotence, and continuity of the integer trace gives constant rank after shrinking the neighborhood. These arguments permit large nilpotent Jordan blocks.

Put $C=\pi P(Z)\iota$ and $U=P(Z)\iota C^{-1}$. Since $C$ starts at the identity it remains invertible. Then $\pi U=I$ and $U$ identifies $W$ with the image of $P(Z)$. For each operator use
\[
                      M_i(Z)=\pi P(Z)Z_i U .
\]
This is a well-defined holomorphic compression. At the given extension it is exactly $M_i$. If the tuple commutes, each $Z_i$ preserves the image and the expression becomes the restriction in the chosen coordinates. Common diagonalizability therefore passes to this smaller list. On a family of block diagonal extensions with unchanged nodes and nilpotent first input block, the projection is identically $\iota\pi$. Extraction then gives the input list identically along the family.

For orthogonal restrictions let $H$ be the ambient Gram matrix, allowed to vary holomorphically, and suppose $Z_1$ is self-adjoint for $H$. Transposing the contour formula gives $P(Z)^t H=H P(Z)$, since the adjoint here is bilinear. The image and kernel are orthogonal complements and each is nondegenerate. If $H_W$ is the original Gram matrix on $W$, put
\[
        R=H_W^{-1}U^tHU,\qquad \widetilde U=UR^{-1/2}.
\]
Use the power series at $I$ after shrinking once more. Since $R$ is $H_W$-self-adjoint, $\widetilde U^t H\widetilde U=H_W$. In the isometric coordinates the tuple is $R^{1/2}M_i(Z)R^{-1/2}$. This controls the restrictions without needing a continuous choice of individual eigenvectors in the cluster.

The converse construction involves two limits. For the $\nu$th orthogonally diagonal approximation to the input, hold its eigenbasis fixed. The vector perturbation and the linear correction of weights then give a quotient table converging to that approximation's assembled table. Choose the perturbation small enough to give error below $1/\nu$ in the original table coordinates, while retaining all nonvanishing conditions. This yields a single convergent sequence of smoothable tables even if the eigenbases become unbounded. The assertion concerns existence, so the perturbation sizes never have to be computed by the reduction.

\section{The reduction and its size}\label{the-reduction-and-its-size}

\subsection{Explicit output coordinates}\label{explicit-output-coordinates}

We assemble the proof of Theorem \ref{main}. Starting with a nonempty three-SAT instance, use the not-all-equal conversion above. The NP-completeness of three-SAT in the ordinary binary encoding is the complexity input \cite{GJ}. Discard variables without occurrences. Adding a tautological three-literal clause if necessary ensures nonemptiness without changing satisfiability. Repeated literals pose no issue because the positions receive separate coordinates before the path equations are imposed.

With \(b\) the total number of occurrence and intermediate variables, put
\[
 s=\binom{b+1}{2},\quad d=160s,\quad n=d+1,\quad
 a_{\rm aux}=2\binom{d+2}{2}.
\]
The first graded dimension and the table length are
\[
            N=a_{\rm aux}+n-d-2,\qquad L=a_{\rm aux}+n .
\]
In particular the cost of the large constant frame should be distinguished from asymptotic efficiency. This construction would be expensive even for small Boolean instances.

Here is a direct method of writing the rational output. In the auxiliary coordinate space let \(H\) have columns \(h,e_1,\ldots,e_d\), and let \(\Lambda\) be diagonal with the chosen weights. Compute the kernel of \(H^t\Lambda\). Its dimension is \(a_{\rm aux}-d-1\). The first column \(h\) belongs to this kernel. Extend it to a basis there and retain the other columns as a matrix \(Z\). The diagonal coordinate operators on the nodes will be denoted by \(D_i^{\rm aux}\). A valid list of output forms is
\[
 \begin{aligned}
 Q_0&=(Z^t\Lambda Z)\oplus J,\\
 Q_i&=(Z^t\Lambda D_i^{\rm aux}Z)\oplus (J M_i),
                   &&1\le i\le d .
 \end{aligned}
\]
These equal the quotient formulas because the original tuple space is perpendicular to all of \(H\). Replacing a column of \(Z\) by itself plus a multiple of \(h\) leaves every entry unchanged. The first auxiliary pairing is nondegenerate on the quotient since the radical of the kernel is precisely the line of \(h\). Indeed an element of the kernel perpendicular to the kernel lies in the span of \(H\), and the \(e_i\) have Gram matrix \(I_d\) and pair trivially with \(h\).

In the ordered basis consisting of a unit, the \(N\) quotient vectors and \(d+1\) output vectors, fill the unit row and column by the identity law. For two quotient vectors use the list of the corresponding entries of all the \(Q_i\) as the last \(d+1\) coordinates and zeros elsewhere. Every remaining product is zero. Associativity follows on basis triples because products of three radical vectors vanish, and triples containing the unit satisfy associativity by definition. The quotient by the radical vectors is the scalar field. In particular every element with scalar part \(\alpha\ne0\) is invertible by the finite geometric sum
\[
        (\alpha+v)^{-1}=\alpha^{-1}-\alpha^{-2}v+\alpha^{-3}v^2.
\]
The independent forms make the image of the product on the symmetric square of the first graded piece the entire output space. A nonzero first graded component pairs nontrivially against some vector by \(Q_0\), and a nonzero scalar component acts invertibly. Thus the socle is exactly the output space. These arguments work over the rationals before base change.

\subsection{Correctness on both classes of instances}\label{correctness-on-both-classes-of-instances}

If the formula has a satisfying assignment, the common sign vector gives a square of full support in the bounded-rank basis. The signed relation in each private frame then produces the full-support dependence of \(n\) squares in the larger space. Orthogonal approximation of the corresponding \(d\) operators follows by the isotropic row completion. The auxiliary construction turns this approximation into smoothability of the output table. The proof is existential. Neither a satisfying assignment nor the approximating operators are used to compute that table.

Conversely, assume the output table is smoothable. Quadratic interpolation of the auxiliary nodes guarantees saturation at the specific extension defined by the input. The reconstruction theorem applies to this extension after perturbing each approximating configuration by an arbitrarily small amount to ensure nonzero leading weights. Separation by the first auxiliary coordinate recovers principality on the \(n\)-dimensional summand. If the formula were unsatisfiable, the projective rank-one section in its space of operators with the identity adjoined would have exactly \(d=n-1\) points with zero projective tangent spaces. A diagonal space of dimension \(n\) supplies \(n\) points. Collision contradicts that tangent calculation. This proves the converse and finishes the mathematical equivalence.

\subsection{Bit complexity}\label{bit-complexity}

In this bit count alone, let \(m\) be the input encoding length. The number \(b\) is \(O(m)\) by counting occurrences, since a path joining \(k\) occurrences uses at most \(k-1\) intermediate vertices. The number of equations is linear in \(b\). The ranks of the individual basis matrices are bounded independently of \(m\). One can select a full-rank column submatrix and express the remaining columns in that basis by a nonsingular row minor. This supplies rational rank factorizations whose entries have polynomial bit length. The private frame, its rational complement and the hyperbolic pairs used in the lifting are fixed once. They may be built into the finite description of a deterministic machine. Equivalently the constant search described in the frame proof terminates independently of the input length.

For the moment calculation the square evaluation matrices have order \(\binom{d+2}{2}\) and bounded integral entries. Solve for one set of weights as an affine function of the others by inverting one such matrix. Choose the free values from the integers between one and \(a_{\rm aux}+1\). At each step at most \(a_{\rm aux}\) values can cause one of the remaining nonzero affine functions to become identically zero. Exact coefficient comparisons suffice to select the least admissible value. Keeping the original affine formulas and substituting the chosen integers avoids repeated rational changes of coordinates.

For a square integer matrix of size \(u\) and entries of bit length at most \(v\), Hadamard's bound gives minors of bit length \(O(u(v+\log u))\). Clearing denominators by their product first costs at most the sum of their bit lengths. This gives polynomial bounds at each of the fixed number of linear algebra stages, using rational elimination with reduced fractions or fraction-free elimination. The kernel basis and the selected columns \(Z\) have polynomial bit length by the same minor argument. The displayed block products require only polynomially many additions and multiplications of bounded-depth products of those entries. In particular \(L=O(m^4)\), so even writing a dense list of \(L^3\) rational structure constants takes polynomial time. No decision about a complex orbit closure is used to choose the output.

\subsection{Why the marking issue is avoided}\label{why-the-marking-issue-is-avoided}

The auxiliary point set occurs in the proof as an explicit witness for the extension attached to the target table. An arbitrary smoothing need not retain those nodes or the orthogonal direct sum. Its affine generators provide a different point set, and only after normalization does that set yield operators close to the specified extension. The spectral summand used for restriction becomes available \emph{after} recovery. This order is essential. Restricting the original smoothing along chosen auxiliary coordinates before reconstruction would assume the compatibility that the reduction must prove.

\subsection{A polynomial bound on the entries themselves}

The preceding bit count permits large numerators and denominators. One can strengthen it by using the particular translates in the auxiliary construction. We spell this out because a general bound on the bit cost of elimination would still allow entries of exponential magnitude.

\begin{proposition}\label{rd:unary}
The reduction in Theorem~\ref{main} can output multiplication tables with integer entries of absolute value polynomial in the table length \(L\). In particular the hardness persists for signed unary encoding of the entries. The question concerns smoothability after extension to \(\mathbb C\).
\end{proposition}

\begin{proof}
Put \(D_2=\binom{d+2}{2}\) and call the two translates of the degree-two interpolation set \(P_3\) and \(P_7\), according to their translation vectors. Write \(z=p-7\mathbf 1\), \(s=\sum_i z_i\). The cardinal polynomials for \(P_7\), indexed by the node displacement from \(7\mathbf1\), are
\[
\begin{aligned}
 \ell_0(z)&=(1-s)(2-s)/2,&
 \ell_{u_i}(z)&=z_i(2-s),\\
 \ell_{2u_i}(z)&=z_i(z_i-1)/2,&
 \ell_{u_i+u_j}(z)&=z_i z_j\quad (i<j).
\end{aligned}
\]
Evaluation on the displacements of total degree at most two gives the identity matrix. Let \(\Phi\) on polynomials of degree at most two sum the coefficients of \(p_i^2\). It annihilates constants, linear functions and mixed monomials. It is invariant under translation, and hence
\[
 \Phi(\ell_0)=d/2,\quad \Phi(\ell_{u_i})=-1,\quad
 \Phi(\ell_{2u_i})=1/2,\quad \Phi(\ell_{u_i+u_j})=0.
\]
Assign the same positive integer \(t\) to every first-translate weight. For a second-translate node \(7\mathbf1+a\) set
\[
 \lambda_{7\mathbf1+a}
   =\Phi(\ell_a)-t\sum_{p\in P_3}\ell_a(p-7\mathbf1).
\]
By interpolation these weights represent \(\Phi\), precisely the required three moment conditions. For \(p\in P_3\), each \(z_i\) belongs to \(\{-4,-3,-2\}\). Thus each cardinal polynomial has a fixed strict sign on that entire set. The cardinal values are integers, since each product of two consecutive integers is even. Each slope therefore has magnitude at least \(D_2\), which exceeds every \(|\Phi(\ell_a)|\). We may take \(t=1\) for every dimension. The weights are half-integral and have magnitude \(O(d^4)\), since there are \(O(d^2)\) nodes per translate and each cardinal value has magnitude \(O(d^2)\).

For the quotient basis, use the affine simplex \(B\) consisting of \(3\mathbf1\) and \(3\mathbf1+u_i\). For a node \(p\) outside \(B\) write
\[
 (1,p)=\sum_{b\in B}\beta_b(p)(1,b).
\]
These coefficients are integers of magnitude \(O(d)\), given by the coordinates of \(p-3\mathbf1\) and one minus their sum. With \(\delta_p\) the coordinate unit of the node space take
\[
 z_p=2t\,\delta_p-2\lambda_p
             \sum_{b\in B}\beta_b(p)\delta_b .
\]
Indeed \(H^t\Lambda z_p=0\) since all simplex weights are \(t\). These are integral columns of magnitude \(O(d^5)\). They are a basis over \(\mathbb Q\) of the kernel, as seen by restricting to the non-simplex coordinates. In that basis the all-ones vector has coefficient \(1/(2t)\) at every column. Deleting any one column therefore gives a basis modulo the constant line. Take the retained columns for \(Z\).

Each entry of the auxiliary parts of the output forms now belongs to \(\tfrac12\mathbb Z\) and has magnitude \(O(d^{16})\), by summing over \(O(d^2)\) nodes with bounded coordinates. For the original tuple parts there is a common denominator independent of the formula. To see this, each \(P_j\) has at most a constant number of active rows and columns and entries in a fixed finite set, by the occurrence count. After deleting zero rows and columns there are only finitely many patterns. Choose one rational rank factorization per pattern and pad by zeros. The fixed hyperbolic lift, the private frame and the products of pairs of column entries introduce only finitely many further scalar values. Multiplication by \(J\) in this reduction merely permutes rows.

Finally multiply all the product forms by the same fixed positive integer clearing both sets of denominators. This change is induced by scaling the last graded piece of the output by that integer, leaving the unit and first graded piece fixed. It preserves the algebra up to rational isomorphism. Since \(L=O(m^4)\) for input size \(m\) and \(L\ge d\), writing out the resulting dense table even with unary entries takes polynomial time in the original input size. No assertion of flatness for an integral model at every prime is needed.
\end{proof}

\subsection{The reduction inside the Hilbert scheme}\label{tangent-test}

The multiplication table gives a presentation on $N$ generators without
any auxiliary choice of a defining ideal. This makes it possible to locate
the reduction relative to a geometric test for nonsmoothability. We first
describe the presentation and its behaviour under deformations.

For this subsection reset $m=d+1$, $V=\mathbb C^N$, $W=\mathbb C^m$ and
$S=\operatorname{Sym} V$. Let $q:S_2\to W$ be the surjective product
map. Since the images of the generators span the first graded piece,
the natural graded map $S\to A$ has kernel
\[
 I=K\oplus S_{\ge3},\qquad K=\ker q,\qquad
 \dim K=\binom{N+1}{2}-m.
\]
The image of $1$ fixes the unit. The quotient is free on any choice of
$1$, the $N$ generators and $m$ quadratic monomials with independent
images. Such monomials exist because $q$ is onto. This last choice is
a coordinate chart, with the nonvanishing of one minor as its domain
of definition.

\begin{proposition}[Tables and embedded points]\label{embedded}
For the presentation above the table is smoothable precisely when
$[I]\in\operatorname{Hilb}^L(\mathbb A^N)$ is in the closure of the
locus of $L$ distinct points. A presentation by rational equations for
this embedded instance is computable in polynomial time.
\end{proposition}

\begin{proof}
On the monomial chart the universal quotient has the indicated basis.
Its structure constants are regular in these coordinates. Thus a limit
of reduced point schemes in this chart gives a limit of split tables.
For the other direction, take split products tending to the given one.
The unit is regular near the limiting table by the inverse
left-multiplication formula in Section~4. Keep the images of the
generators fixed as vectors. Evaluation of the chosen list of monomials
remains a basis on an open neighborhood. Consequently these generators
give surjective algebra homomorphisms from $S$ onto the nearby split
algebras. Their kernels define reduced schemes of $L$ distinct points.
The coefficients expressing every product of a generator and a basis
monomial in the basis converge by matrix inversion. These are chart
coordinates for the quotients. Equivalently the evaluation maps onto
the free module on this basis give a finite flat family on the open
set of tables under consideration. Its special kernel is $I$.
The argument is the local version of the correspondence with generating
tuples in \cite[Proposition~4.1]{rcPoonen}.

For a rational instance choose a basis of the nullspace of the matrix
of $q$ by rational elimination and append the full list of cubic
monomials. These span the ideal as ideal generators. There are at most
$\binom{N+1}{2}+\binom{N+2}{3}$ entries in the list, and the same minor
bounds used for the table apply to the nullspace computation.
\end{proof}

Thus the reduction gives hardness on a homogeneous input stratum of
the Hilbert scheme with varying ambient dimension. The smoothing itself
is free to leave that stratum. Requiring a path entirely through
homogeneous ideals would change the problem.

\begin{proposition}[The tangent test on the hard instances]\label{tg}
For every output of the Boolean reduction, put
$X=\operatorname{Hilb}^L(\mathbb A^N)$. Then
\[
 \dim T_{[I]}X\ \ge\
 m\left(\binom{N+1}{2}-m\right)>NL.
\]
In particular the multiplication tensor $\mu_A$ satisfies
\[
 \operatorname{rank}\Phi_{\rm tg}(\mu_A)<L(L-1)(L-2)
\]
on both classes of inputs, where $\Phi_{\rm tg}$ is the tangency
flattening of \cite{DM}.
\end{proposition}

\begin{proof}
Choose a complement $U$ of $K$ in $S_2$. For every map $a:K\to U$
take the ideal with degree-two piece the graph of $a$ and with all
degrees at least three unchanged. Its quotient has the fixed basis
$1,V,U$ in block notation. In particular this gives a flat family over
$\operatorname{Hom}(K,U)$. Over the dual numbers the relation for $k\in K$
becomes $k+\epsilon a(k)$. Its class in the undeformed quotient is
controlled by $a(k)$, with $U$ mapping isomorphically onto $W$.
Two different maps give different infinitesimal ideals, as reduction
of their graph equations modulo the fixed complement immediately
shows. This proves the tangent lower bound. It counts actual variations
of the quadratic subspace even before allowing translations.

Here $m=d+1$, $N=(d+1)(d+2)-1$ and $L=N+m+1$, by the two translates of the
interpolation set and the $d+1$ dimensional input tuple. In particular
$m\ge6$, $N\ge2m$ and $L<2N$. We have
$\binom{N+1}{2}-m\ge N^2/2$, so the claimed inequality follows.
Finally \cite[Theorem~1.1 and Corollary~4.8]{DJOSS} give the identity
\[
 \operatorname{rank}\Phi_{\rm tg}(\mu_A)-L(L-1)(L-2)
      = NL-\dim T_{[I]}X .
\]
Substitution proves the conclusion.
\end{proof}

The dimension of the distinct-point locus is $NL$, so a tangent
dimension below $NL$ would obstruct smoothability. Equivalently,
the excess-rank test of \cite[Corollary~3.9]{DM} would obstruct
minimal border rank. Proposition~\ref{tg} places the entire reduction
strictly on the other side of that threshold. In particular one may
include the strict inequality as an additional promise in
Theorem~\ref{main}. This conclusion concerns that specific rank test.
It gives no general statement about the power of other flattenings or
of higher-order deformation calculations.

\section{A linear family for all homogeneous quadratic systems}\label{a-linear-family-for-all-homogeneous-quadratic-systems}

Let \(k\) be any characteristic-zero field. In this section a split formal smoothing of an algebra of length \(L\) means structure constants over \(k[[t]]\) reducing to the given table and giving \(k((t))^L\) on the generic fibre. This is stronger than geometric smoothability over a nonclosed field.

\begin{theorem}[Affine family]\label{thm8}
 For \(f\) homogeneous quadrics in \(b\) variables there is an injective affine-linear map from their coefficient array to multiplication tables of local algebras with radical cube zero. The map is defined over the rationals with polynomial size and construction cost. For every specialization over \(k\),

\[
\text{a nonzero common zero over }k
\iff \text{a split formal smoothing over }k.
\]

Over \(\mathbb C\) this also characterizes ordinary smoothability. Over \(\mathbb R\) it characterizes Euclidean approximation by split real algebras. A single map works for all these tests. Assume \(b,f\ge1\), adding a zero equation if needed.

\end{theorem}

We use the fixed frame, diagonal extension, recovery theorem and auxiliary construction. The field arguments are detailed in the split limit argument.

\subsection{Linear checks with one extra square}\label{linear-checks-with-one-extra-square}

Index a basis \(S_j\) of symmetric \(b\) by \(b\) matrices by upper triangular positions, with ones in the indicated symmetric positions. Write \(S=\sum_j a_j S_j\) and \(q_i(x)=\sum_j p_{ij}a_j\) when \(S=xx^t\). Use \(m=f b(b+1)/2\) labels \((j,i)\), each with a scalar \(z_{ji}\). Use a distinguished coordinate \(e\), \(f\) coordinates \(u_i\) and two fresh coordinates \(v_{ji},w_{ji}\) per difference with \(1\le i<f\). Coordinate names also denote standard vectors. Write \([v,w]=vw^t+wv^t\) in this construction. Take the coefficient matrices \(P_{ji}\) in
\[
\begin{aligned}
 P(z)={}&\sum_j z_{j1} S_j+z_{11}ee^t\\
 &+\sum_{i=1}^f\left(\sum_j p_{ij}z_{ji}\right)[e,u_i]\\
 &+\sum_j\sum_{i=1}^{f-1}(z_{j,i+1}-z_{ji})[v_{ji},w_{ji}].
\end{aligned}
\]
Extend the original matrices by zero, with \(j=1\) denoting the first diagonal. Adjoin \(ee^t\) as an independent generator. Independence follows first from the original block, then the difference checks, then the extra entry.

A square in this span has zero check coordinates since their diagonals are zero. With no cross entries between the original coordinates and \(e\), it is either \(ee^t\) up to scale or a solution square in the original block. Conversely every solution square occurs by taking \(z_{ji}=a_j\) and subtracting \(a_1 ee^t\). The point \(ee^t\) is isolated with zero projective tangent, since all original and difference entries of a tangent there vanish, forcing all \(z\) to vanish. Near a solution square the same description holds scheme-theoretically. A nonzero original pivot kills the \(e\) and check components by the zero cross entries with the original block, and the remaining equations are precisely the quadrics after eliminating the differences.

\subsubsection{Local equations and the role of the separate pairs}\label{local-equations-and-the-role-of-the-separate-pairs}

Over a field the zero diagonal of a check coordinate kills that coordinate in a vector square. This inference would be invalid with nilpotent coefficients. Instead, in the chart of a nonzero original diagonal entry normalize that entry to one. The two-row minors identify the matrix with its normalized pivot column times its transpose. The zero cross entries in that column kill the extra coordinate and \emph{all} the check coordinates as functions. The difference entries eliminate the repeated variables. The original block gives the remaining \(a_j\), the extra diagonal fixes the coefficient of the extra generator, and the equation entries impose exactly the quadrics. The elimination uses polynomial identities with no extraction of roots.

At the point \(ee^t\) normalize the \(ee\) entry to one. The original coordinates and all \(v,w\) entries of the pivot column are zero by construction. Therefore the whole original block is zero and the difference entries are zero too. It follows first that \(z_{j1}=0\), then that \(z_{ji}=0\) for every \(j,i\). Now all the \(u\) entries in the pivot column vanish. Thus this chart is a single reduced point.

At a square \(ee^t\) a tangent to the rank-one cone has the form \(e\xi^t+\xi e^t\). Entries in the row or column of \(e\) can vary freely to first order. To see the danger, consider a single original monomial and two tests, and imagine placing the difference on that row as well. Set \(z_{11}=0\) and \(z_{12}=\epsilon\) over \(\mathbb C[\epsilon]/(\epsilon^2)\). After adding \(ee^t\) the resulting matrix would be
\[
 ee^t+\epsilon[e,p_{21}u_2+v]
  =(e+\epsilon(p_{21}u_2+v))(e+\epsilon(p_{21}u_2+v))^t ,
\]
where \(v\) would be the difference coordinate. This would supply an unwanted projective tangent even when the quadrics have no projective solution. The separate pair \([v_{11},w_{11}]\) forces its coefficient to vanish at first order and indeed throughout the pivot chart. Both diagonal entries of this pair are kept zero, so no rank-one point is introduced there. Keeping the variable coefficients on the distinguished row still allows affine dependence in the next step.

\subsection{Lifting without quadratic parameter dependence}\label{lifting-without-quadratic-parameter-dependence}

Use a private \(c\)-space per label and the frame \(Y,D\) with \(c=40,\ell=160\). Choose \(X_{ji}\) on the original, extra and check rows such that

\[
X_{ji} D Y^t=0,\qquad X_{ji} D X_{ji}^t=P_{ji}.
\]

This can be done affinely with \textbf{only the row indexed by \(e\) varying}. The orthogonal complement of the frame rows modulo those rows contains \(c\) rational hyperbolic pairs by Witt decomposition for the split form. Use a separate pair for each symmetric off-diagonal entry, putting a fixed isotropic basis vector of the pair on one row and the coefficient times its partner on the other. In a variable term use the \(e\) row for the coefficient. In a difference term use the \(v,w\) rows with coefficient \(1\) or \(-1\). For a diagonal entry \(a\) take the vector \((1,a/2)\) in a pair. The original block uses at most one pair, the extra diagonal at most one, and the equation entry at most one, and the adjacent difference entries at most two. Lift these fixed pairs to the complement. In particular a varying coefficient changes the \(e\) row in a nonzero fixed direction.

For each column \(l\) let \(v_{jil}\) consist of the corresponding column of \(X_{ji}\) and the column \(y_l\) in its private block, zero elsewhere. Its square has only one possibly quadratic entry, at \(ee\). As generators take

\[
ee^t,\qquad v_{jil}v_{jil}^t-(v_{jil})_e^2 ee^t.
\]

These are affine-linear in the input. Their span \(W\) is unchanged from using the full squares. The mixed extra-private entries recover each varying coefficient since a changed column has nonzero \(y_l\). Signed summation of the full squares within each label gives \(P_{ji}\). By the unique dependence in each private block any combination vanishing on those blocks is such a signed sum plus the extra square. Hence the generators are independent.

The projective rank-one section consists of the \(\ell m\) private points, the extra point, and the original solution scheme. To verify this, a symmetric rank-one matrix is a square up to scale, also in local pivot charts by the minors. Two different private components cannot both be nonzero because their cross block vanishes. With one private component nonzero, the frame lemma fixes it up to scale and the mixed entries then force the remaining components, since the signed relation has zero mixed part. For tangents the other private variations vanish by cross entries, and after subtracting the radial direction the active private variation vanishes by the frame lemma. All private diagonal blocks of the variation are now zero so all mixed blocks are zero, forcing the remaining variation to vanish. At an original or extra point the projection to private squares alone could allow infinitesimal private vectors. Here is the additional check. In a pivot chart let \(J\) be the ideal generated by private vector entries in the local ring. The private diagonal blocks lie in \(J^2\), so modulo \(J^2\) the coefficients in each group are signed multiples. Thus mixed entries vanish modulo \(J^2\), giving \(J=J^2\) by the pivot and then \(J=0\) by Nakayama. The previous description on the original and extra blocks applies.

\subsection{The tuple and the table}\label{the-tuple-and-the-table}

Put \(d=\ell m+1\), \(n=d+1\) and \(a=b+1+f+2(f-1)b(b+1)/2+cm\). Then \(a\le\ell m/2\). Use on \(k^n\) the metric pairing first and last \(a\) coordinates hyperbolically, with the middle space consisting of \(\ell m/2-a\) further hyperbolic pairs and two lines of norm \(-1\). Insert the \(d\) affine generators in the upper right \(a\) by \(a\) corner as operators \(M_i\). They are self-adjoint with pairwise zero products. Apply the auxiliary construction with this fixed form. The constant vector and its first images are wholly auxiliary, so the quotient is the fixed auxiliary quotient plus the original tuple space. Its variable forms are just the fixed metric times the operators on that summand. Consequently the final table remains affine-linear and injective on coefficients. The dimension is polynomial and all fixed rational data are obtained by the constructions in the preceding sections.

The descent argument proves both implications and explains why the two final negative lines and the extra square are present.

\subsection{A relative rank-one calculation}\label{sc-relative}

Here is a relative version of the calculation that will be useful when
the parameter scheme has nilpotents. The homogeneous feasibility problem
is familiar from the homogeneous Nullstellensatz and resultant problems
\cite[Definitions 1--2]{rdGKP}. In the present construction the
number of equations can differ from the number of variables. More
importantly, the coefficients may be functions on a base. Retaining
their scheme of solutions requires some care even if one plans to use
only the complex decision problem.

Let $B$ be the affine coefficient space over $\mathbb Q$, and let
$\mathcal X\subset B\times\mathbb P^{b-1}$ be the common zero scheme
of the universal quadrics. In the projectivization of the span of
$I_n,M_1,\ldots,M_d$, form the relative scheme $\mathcal R$ cut out by
all two-rowed minors. With $d=\ell m+1$ as above, we claim an
isomorphism over $B$
\[
     \mathcal R \simeq
       \mathcal X\ \amalg\ \coprod_{\nu=1}^{d} B .
\]
In particular the isomorphism commutes with every change of base.
The $d$ sections on the right represent the full private squares and
the extra square. They need not be coordinate sections in the basis
of affine generators.

To see first that the moving span gives projective coordinates over
$B$, consider the matrix of its vectorized generators. It has full
column rank in every geometric fibre by the independence argument.
Its maximal minors generate the unit ideal, so on the corresponding
open cover the coordinates are read by regular linear maps.
The middle block of a member of the span is a scalar identity. At every
geometric rank-one point that scalar vanishes. Choose a nonzero entry of
the corner. The minor through it and any middle diagonal entry is the
corner entry times the scalar up to sign, since the two cross entries
are zero. Hence the scalar vanishes in the local ring. We may work in
the symmetric corner itself.

On a private pivot chart normalize the pivot diagonal to one. The
private block is in the fixed span of the frame squares. Its minors
cut out a disjoint union of reduced rational points in that chart.
Indeed this holds after extension to an algebraic closure by the
frame argument, and the points are defined by the given rational
columns. Equality of the two ideals descends by faithful flatness of
field extension. Their base change to $B$ therefore fixes the entire
private pivot column on each of these components. The other private
coordinates vanish by the zero cross blocks. Within the selected
group the coefficients are determined up to the signed relation,
which contributes zero to the mixed block identically over $B$.
Thus the nonprivate part of the pivot column is determined too.
The full square with this pivot gives an inverse section. No
additional equation on $B$ arises.

At any remaining point normalize a nonprivate diagonal pivot. For each
private group the map from its coefficients to its private block has
constant rational matrix. Modulo the square of the ideal of private
coordinates its kernel is still generated by the signed vector,
because a rational splitting of image and kernel survives any base
change. The mixed block then vanishes modulo that square. Applying
Nakayama's lemma \cite[Tag 00DV]{scStacks} to the ideal of private
coordinates in the local ring eliminates it, without any reducedness
assumption on the base. The original and extra pivot calculations
apply verbatim. The local identification with the original projective
scheme is independent of pivot, since the inverse reads the line of
the original column and the forward map takes its square. This
proves the claim. In particular a nonreduced solution scheme cannot
gain additional infinitesimal directions from the private coordinates.

\section{Split limits over the ground field}\label{split-limits-over-the-ground-field}

Use the notation of the affine family. Here we supply the field details of its proof.

\subsection{From a point to a smoothing}\label{from-a-point-to-a-smoothing}

First suppose a solution vector \(x\) has no zero entries. Put \(a_j=(xx^t)_j\) in upper triangular coordinates. The relation

\[
\sum_{j,i,l} a_j D_{ll} v_{jil}v_{jil}^t-x_1^2 ee^t-xx^t=0
\]

uses all \(n\) squares. Regard \(x\) as supported on its original block. Write \(V\) for the matrix of their columns and \(\Delta\) for the diagonal of the displayed coefficients. Then \(V\Delta V^t=0\). Every group of signed coefficients splits into hyperbolic pairs, since it has equal numbers of \(a_j\) and \(-a_j\). The remaining two entries are \(-x_1^2,-1\). Thus \(\Delta\) is isometric over the ground field to the chosen metric \(J\) of the tuple.

Extend the row span of \(V\) to a totally isotropic \(a\)-plane for \(\Delta\) by Witt decomposition. Perturb the rows within it to full rank, for example by adding a parameter times a basis. For full rank complete the rows to an invertible matrix \(R\) with \(R\Delta R^t=J\) using hyperbolic partners and an isometry of the residual forms by Witt cancellation. These operations are over the field of rational functions in the perturbation parameter. Multiply the first and last row blocks by \(u^{-1}\) and \(u\) respectively, preserving \(J\). The resulting columns \(w\) are mutually orthogonal for \(J\) because \(J^{-1}=J\). The operators \(u^2 w w^t J\) are simultaneously diagonal in that basis. As \(u\) goes to zero they give the upper corner squares of the perturbed top columns. Take the fixed linear combinations removing the extra diagonal entries from the full squares and retain the extra generator. On removing the row perturbation we obtain the prescribed tuple.

If the given nonzero \(x\) has zero entries, use \(P=I+sB\) with \(B\) chosen so every component of \(Px\) is nonzero over \(k(s)\). Apply the construction to the quadrics \(q_i(P^{-1}z)\) with solution \(Px\). The resulting input coefficients tend to the initial ones. The correction by the extra square still uses \((Px)_1^2\), a nonzero square in that field.

For clarity, the positive part of the auxiliary construction works rationally. In an orthogonal eigenbasis for the perturbed tuple give \(h\) a new parameter in every added coordinate. Correct the auxiliary weights by solving the affine moment equations as there. All quotient bases may be taken in rational charts tending to the original lifts, by solving linear systems with a nonsingular limiting minor. This gives an interpolating point configuration over the iterated rational function field. Scaling its filtered basis as in the configuration criterion gives a split algebra over one more rational parameter, tending to the induced table. The isomorphism to a split product is given by the invertible evaluation matrix.

All these successive limits give a single split formal smoothing. For finitely many rational entries take the outermost parameter equal to \(t\), and successive inner parameters equal to sufficiently large positive powers of \(t\). In each numerator and denominator the lowest exponent in the innermost parameter takes priority, then the next, and so on, by choosing the weights recursively on the finite sets of monomials. Include all nonzero denominators and change-of-basis determinants. Entries with finite successive limits have the required constant terms and no poles, and the generic isomorphism remains invertible. This proves sufficiency even with rational-function degenerations. Over the reals or complexes one can also take small nonzero numerical \(t\).

\subsection{From an arbitrary split smoothing to a point}\label{from-an-arbitrary-split-smoothing-to-a-point}

Let \(\mathcal O=k[[t]]\) and \(K=k((t))\). Given a split generic product, take the affine generators and quadratic complement as in the configuration criterion, lifting the unit as the actual unit. It is regular since multiplication by the special unit is invertible nearby. The affine annihilator weights can be chosen so the induced forms have coefficients in \(\mathcal O\) reducing to the desired forms. If some entries of \(w_0\) vanish, perturb it by sufficiently high powers of \(t\) times other basis weights. In case every relation vanishes at a coordinate, first perturb the entire configuration over \(K\) by arbitrarily high powers of \(t\). Full affine rank and the selected quadratic basis persist. Inverting their evaluation matrix and forming the induced weights and forms are rational operations continuous at that matrix. The required nonvanishings are dense in this topology since a nonzero polynomial over the infinite field \(K\) cannot vanish on a product of open balls. This preserves reduction of the forms. The quotient metric can be identified with its special value by the formal square root at the identity.

Now apply the reconstruction argument at the given auxiliary extension. We spell out why the continuity argument gives descent to \(K\).

\begin{itemize}
\tightlist
\item
  The commutator images have rank at most \(q\) on the generic configuration and rank \(q\) after reduction. A unit minor gives integral local bases. The metric equation has a one-dimensional solution space on both fibres. Normalize by a unit entry at the special solution. Solving by unit minors gives regular coefficients with the prescribed residues.
\item
  Over an algebraic closure of \(K\) one can rescale \(h\) to achieve this metric. The intertwiner line likewise has a unit chart. Its remaining scalar square is determined by a bivector entry and reduces to the square of the specified nonzero scalar at the special extension. It therefore has a square root in \(\mathcal O\) with that residue, by the formal expansion at a unit square. This recovers \(B\) over \(\mathcal O\). The subsequent injective linear systems give the remaining blocks over \(\mathcal O\) by unit minors.
\item
  These operators agree up to simultaneous conjugacy over the algebraic closure with the generic diagonal extension. Its eigenvalues are in \(K\). Hence the recovered tuple is simultaneously diagonalizable over \(K\) itself, since the joint kernels are defined over \(K\) and their dimensions are unchanged by extension.
\end{itemize}

The first operator reduces to a zero-eigenvalue block of size \(n\) and a block with nonzero eigenvalues. Its characteristic polynomial splits into coprime monic factors lifting these two parts by Hensel's lemma. The Bezout projector gives an invariant free direct summand over \(\mathcal O\) lifting the size-\(n\) block, since the resultant is a unit. In lifted bases the restricted tuple reduces to the \(M_i\) and is simultaneously diagonalizable over \(K\).

The identity and the \(d=n-1\) operators stay independent by a unit minor. Their generic span is the whole diagonal algebra in a suitable basis. Its \(n\) rank-one projector lines specialize to \(k\)-rational projective rank-one points in the special span by primitive rescaling. A rank-one point in that span has zero identity coefficient since adding a nonzero scalar to a square-zero operator gives an invertible matrix. A minor through a middle diagonal position and a nonzero corner pivot forces the identity coefficient to vanish even locally. Hence the rank-one section is the one in the affine family.

Without a \(k\)-point of the quadrics only \(n-1\) rational points are available, all with zero projective tangent. Two projector lines must coincide after reduction. Normalize both at the same unit pivot to one and divide their difference by its highest common power of \(t\). Its reduction is a nonzero direction of zero pivot in the special span by the unit minor. Subtracting the two sets of minors gives the tangent equations after division, a contradiction. This proves necessity.

For ordinary complex or real Euclidean approximation one uses convergent bases and the spectral projector of the auxiliary construction instead. Over the reals the normalized intertwiner square near its limiting nonzero square has a real branch. The recovered operators are diagonalizable over the reals since the diagonal extensions have real eigenvalues. Projective compactness and normalized secants in a pivot chart give the identical collision contradiction. Over the complex numbers the Euclidean and Zariski closures of the split orbit agree by constructibility.

\subsection{The two field issues in the argument}\label{sc-field}

There are two distinct field questions here. On the positive side it
is essential to obtain a diagonalizing basis over the rational function
field itself. On the negative side we need rational limiting projector
lines, even when the variety of all geometric rank-one points has
additional components over an extension.

\paragraph{The form used in the completion.}
For each $a\ne0$ the two vectors
$(1,1)$ and $(1/(2a),-1/(2a))$ have Gram matrix
$\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$
for $\operatorname{diag}(a,-a)$. The last two coordinates are handled
by rescaling the first of them by $1/x_1$. This identifies the
ambient form without choosing a square root of any $a_j$. For
independent mutually orthogonal isotropic rows $u_i$, solve for
dual rows $v_i$ with $\langle u_i,v_j\rangle=\delta_{ij}$. The
replacement
\[
        v_i\longmapsto v_i-
             \frac12\sum_j\langle v_i,v_j\rangle u_j
\]
makes the dual rows mutually orthogonal and isotropic as well.
The resulting hyperbolic summands can be cancelled from both forms
by Witt cancellation \cite[Theorems 1.27 and 8.4]{scEKM}, using the
equivalence of quadratic and symmetric bilinear forms in characteristic
zero. The same construction applied to a basis of the initial row
span leaves enough hyperbolic pairs to extend that span to the required
dimension. These operations are over the field currently in use, even
when it contains indeterminates. Finally $R\Delta R^t=J$ implies
$R^tJR=\Delta^{-1}$ because $J^{-1}=J$. The resulting eigenvectors
are orthogonal with nonzero norms. Unit norms are unnecessary.

\paragraph{An integral projector and its special lines.}
Write $T$ for the recovered first operator over $\mathcal O$.
Its characteristic polynomial reduces to $X^n g(X)$ with $g(0)\ne0$.
The complete local ring $\mathcal O$ is henselian, so this coprime
factorization lifts to $a(X)b(X)$ with $a$ reducing to $X^n$ and
$b$ reducing to $g$ \cite[Tags 04GE and 04GM]{scStacks}. The
Sylvester matrix is invertible over $\mathcal O$ because its reduction
is invertible. Solve for $u,v$ with $ua+vb=1$. The polynomial $vb$
is one modulo $a$ and zero modulo $b$. Its square minus itself is
divisible by $ab$, hence $v(T)b(T)$ is an idempotent by
Cayley--Hamilton. Its image is a direct summand whose reduction is the
desired nilpotent block. Lifting bases of image and kernel modulo $t$
gives a basis over $\mathcal O$ by the determinant test. Commutation
makes the summands invariant for every operator.

For the restricted tuple let $U$ be the matrix of vectorized columns
of the identity and the $d$ operators. If a vector $v$ in the
$K$-span is integral, its coefficient vector is integral too, by
applying the inverse of the selected unit minor of $U$. Thus primitive
rescaling of any generic projector gives a nonzero special vector in
the correct span. If two such vectors specialize to the same line,
divide each by a common choice of pivot entry, a unit in both cases.
Their difference divided by its largest common power of $t$ is still
integral in that span. For every quadratic minor $m$, writing the two
normalized vectors as $z$ and $z+t^j w$ with $j>0$ gives
\[
                   (dm)_z(w)+t^j m(w)=0 .
\]
The reduction of $w$ is nonzero with zero pivot. It therefore supplies
a nonzero projective tangent at a rational point, impossible on any
of the $d$ isolated sections in Section~\ref{sc-relative}. This
calculation uses no assertion that the full special rank-one scheme
splits over $k$.

\section{Scheme-theoretic linear sections of the smoothable locus}\label{scheme-theoretic-linear-sections-of-the-smoothable-locus}

Work over \(\mathbb C\). Let \(\mathcal S_L\) be the reduced closure of the orbit of the length-\(L\) split multiplication table, in the affine space of all bilinear products. For every ideal \(I=(f_1,\ldots,f_r)\) in \(R=\mathbb C[t_1,\ldots,t_m]\) there is an affine-linear embedding \(\mu\) into that space, entirely consisting of associative commutative local products with radical cube zero, such that

\[
\big(F(\mu(t)):F\in I(\mathcal S_L)\big)=I .
\]

No radical is taken on the left. Size is polynomial for polynomial-size algebraic branching programs, including dense input. For arbitrary arithmetic circuits this also gives the abstract scheme by adjoining gate variables and the gate equations.

\subsection{The parameter system}\label{the-parameter-system}

Use acyclic linear recurrences in homogeneous unknowns \(x_0,x_1,\ldots,x_b\). For each branching program let the source value be \(x_0\) and each subsequent value be the sum of earlier values multiplied by affine-linear edge labels in \(t\). Require the terminal values to be zero. Add dummy recurrences \(y_j=t_j x_0\) to retain every parameter independently. Multiply every linear equation by every homogeneous coordinate to obtain quadrics with affine-linear coefficients. On each projective chart these impose precisely the linear equations. The recurrences force \(x_0\ne0\) at every projective point. In its unit chart they eliminate all unknowns, leaving exactly \(I\). Thus the projective solution scheme is \(\operatorname{Spec}(R/I)\) with its given morphism to parameter space.

Apply the affine family. Its coefficient map is affine-linear and injective so this is an affine embedding. Write \(J\) for the ideal pulled back from \(\mathcal S_L\).

\subsection{Inclusion in the prescribed ideal}\label{inclusion-in-the-prescribed-ideal}

Use independent coefficients for every quadric on the chart \(x_0=1\). The incidence of coefficients and a solution there is an affine space, because the coefficient of \(x_0^2\) in each equation can be eliminated. Every smoothability equation evaluated on the affine family vanishes identically on this incidence by the positive direction of the split limit argument and reducedness of the incidence. Substitute the parameter coefficients and the solution over \(R/I\) to get \(J\subset I\). This step works with nilpotent parameters.

\subsection{Local extraction on the ambient space}\label{local-extraction-on-the-ambient-space}

Fix a closed point in the prescribed scheme. We describe holomorphic functions on an ambient neighborhood of its table which vanish on \(\mathcal S_L\). The extension off that locus matters for ideal equality.

First project the product to the final graded piece on pairs of vectors of the fixed first graded piece, using the nearby unit in place of the original scalar basis vector. More explicitly, obtain a candidate unit by inverting left multiplication by the old unit on the old unit. Keep the other basis vectors fixed and read the last coordinates in this new basis. On split associative products this is the actual unit, and the chosen affine and quadratic monomials remain a basis locally. Thus these forms come from configurations by the configuration criterion. On the affine family the operation is exactly the original form list. If necessary symmetrize and identify the leading metric by a local square root.

The formulas of the reconstruction argument give holomorphic candidate extension matrices locally. To specify them even where equations fail, select independent commutator columns, a left inverse by a fixed minor, and express the bivectors in those coordinates by that left inverse on both indices. Use the normalized inhomogeneous subsystems of the metric and intertwiner equations with invertible minors and the square root branch at the prescribed value. Use the full-column minors for the remaining systems. All choices work on a neighborhood by openness. On sufficiently general split tables these operations give a simultaneous conjugate of the diagonal extension, since all relations hold, the affine weights can have nonzero first entries, and the commutator rank is bounded above by the selected rank. Such tables are dense near the point by the configuration argument, or by varying the independent affine generators and output coordinates on a split table. On the entire nearby pencil the formulas give its specified extension exactly, using the fixed auxiliary normalization of \(G\) and the continuous sign of \(B\).

Take the spectral projector separating the \(n\)-space by the first operator, projecting its image to the fixed limiting \(n\)-space. In arbitrary nearby data compress the remaining operators by this projector. On the affine family this returns the corner tuple. On the general split tables it gives simultaneously diagonalizable matrices. Together with the identity they remain independent. This constructs a holomorphic map to \(n\)-dimensional matrix spaces with the asserted two properties.

\subsection{The final point}\label{the-final-point}

At our fixed parameter the rank-one section of this matrix space consists of precisely \(n\) reduced points. The \(n-1\) known points were checked in the affine construction. The last is the single reduced solution in the fibre of the recurrence system. The argument with a middle pivot in the split limit argument removes the identity direction scheme-theoretically.

Near each point use a projective chart in the moving span. Choose \(n-1\) minor equations independent in the chart coordinates at that point, possible because its projective tangent is zero. The analytic implicit function theorem gives one candidate point there as a holomorphic function of the ambient table. The remaining minors at this candidate generate the local equations for the existence of the point, since the chosen equations eliminate the chart coordinates. There are no other points outside these disjoint neighborhoods for sufficiently small changes, by projective compactness.

For general nearby split tables the extracted diagonal space has \(n\) distinct rank-one points. Each neighborhood therefore supplies one, and all residual equations at the last candidate vanish. By continuity they vanish on the local smoothable locus. The analytic Nullstellensatz puts them in the analytic extension of its defining ideal, since a reduced complex algebraic variety has reduced analytification. On pulling back to the affine family their ideal is exactly the analytic extension of \(I\) by the scheme calculation of the affine family and elimination of the recurrences. Thus locally \(I\subset J\) after analytification. The algebraic and analytic local rings have the same completion and completion of a Noetherian local ring is faithfully flat, giving the inclusion algebraically. Away from the prescribed scheme \(J\) is locally the unit ideal by the negative direction of the affine construction. Equality at every closed point proves the assertion.

\subsubsection{Ideal comparison in local coordinates}\label{ideal-comparison-in-local-coordinates}

We detail the elimination at the last candidate because the reducedness of a special fibre alone would not control the dependence on the parameters. Let \(B\) be the analytic local ring of the ambient space of all products at the chosen table. Use variables \(z_1,\ldots,z_{n-1}\) for coordinates in the projective chart of the extracted space, translated to zero at the candidate. Write the minors in these coordinates as \(h_\alpha(b,z)\), with \(b\) the ambient coordinates. The rank assumption is precisely that some \(n-1\) of the \(h_\alpha\) have invertible \(z\)-Jacobian at the base point. Denote these by \(h_1,\ldots,h_{n-1}\).

The holomorphic coordinate change \((b,z)\mapsto(b,h_1,\ldots,h_{n-1})\) fixes \(b\). Quotienting by its last coordinates is therefore evaluation at the holomorphic graph \(z=z(b)\). The quotient by \emph{all} the minors is the ring
\[
                   B/\big(h_\alpha(b,z(b)):\alpha\big).
\]
Because the coordinate change fixes \(b\), it remains invertible after substitution of the affine family, with inverse given by the same substitution in the inverse change. In particular there is no need for flatness of the affine inclusion. On that family the identity coefficient vanishes by the middle pivot minor, the private coordinates vanish by the local ideal argument, and the extra and check coordinates vanish on the original chart. The remaining recurrence variables eliminate in topological order. All of these eliminations preserve the map from the local ring of parameters. Hence the kernel on parameters is exactly the extension of \(I\), including when that ring modulo \(I\) has nilpotents.

For the containment in the ambient smoothability ideal, the residual functions have been shown to vanish on a dense subset of the smoothable germ. Continuity and the analytic Nullstellensatz place them in the ideal of its reduced analytic space. We use the standard analytification and local algebra facts of \cite{GR,M}. One can also compare the two ideals after completing the polynomial local ring at the closed parameter. Both the polynomial and convergent power series local rings have the same formal power series completion. The inclusion obtained in the analytic ring thus holds in the completion. Contracting to the polynomial local ring recovers the inclusion there by faithful flatness. Since a nonzero finitely generated module over the polynomial ring has a maximal ideal in its support, these local tests establish the global equality of Theorem \ref{sections}.

\subsection{Two local issues in the extraction of equations}\label{sc-ideals}

We record explicitly why the argument can be carried out in the
ambient analytic local ring. Two pitfalls are the possibility that
the split tables used to test an equation miss a local branch, and
the possibility that analytification could change the ideal of the
ambient locus. Both questions concern the ambient orbit closure
before taking the affine section.

\paragraph{Testing on a dense set in each neighborhood.}
Fix the old unit and the ordered vectors of the two positive graded
pieces. To describe a split product near the point, one can map
these vectors by an invertible linear map to the algebra of functions
on $L$ labelled points. After replacing the old unit by the actual
unit, their images have the form
\[
           \mathbf 1,\quad X_1,\ldots,X_N,\quad
                         Z_0,\ldots,Z_d.
\]
Here $X_i$ denotes a column of values of a generator. The $Z_j$
may be varied freely in a neighborhood as long as the list stays a
basis. The actual unit in the source stays fixed in such variations:
one prescribes its image to be $\mathbf 1$ and uses the other fixed
vectors as the rest of a basis. Transport of multiplication varies
continuously. The rows dual to the $Z_j$ form a basis of the
annihilator of the first $N+1$ columns.

One can first perturb the $X_i$ so that deleting any evaluation row
from the first $N+1$ columns leaves full column rank. Each required
rank condition is a nonempty open condition, as witnessed for example
by distinct points on a moment curve with the constant column
adjoined. Consequently none of the $L$ coordinate functionals on the
annihilator is identically zero. A small basis change among the $Z_j$
can then arrange that the first dual row avoids all these coordinate
hyperplanes. Invertibility of the chosen quadratic evaluation matrix,
the commutator minor and the other selected minors persists under
sufficiently small changes. Every nearby split table in the open
neighborhood is therefore approximated by the split tables on which
the full reconstruction applies. Since every point of the smoothable
locus is a Euclidean limit of split tables, a diagonal choice of
approximations proves density at each point of that neighborhood.
Irreducibility of the analytic germ has not been assumed.

\paragraph{Why the ambient ideal stays radical.}
Center the ambient coordinates $y$ at the chosen table. Let $P$ be the
localized ideal of the reduced smoothable locus, and set
\[
       A=\mathbb C[y]_{(y)}/P,\qquad
       B=\mathbb C\{y\}/P\mathbb C\{y\}.
\]
The two completions agree with
$\mathbb C[[y]]/P\mathbb C[[y]]$, by taking the same finite Taylor
quotients and using exactness of completion on finite modules.
The ring $A$ is reduced and excellent because it is essentially of
finite type over a field \cite[Tags 07QS and 0BNH]{scStacks}.
Here is the reducedness argument in detail. The injection of $A$
into the finite product of the fraction fields of its minimal
components remains injective on tensoring over $A$ with $\widehat A$,
by flatness. Each factor of the resulting target is a formal fibre
at a minimal prime, hence geometrically regular by excellence and in
particular reduced. Thus $\widehat A$ is reduced. The Noetherian
local ring $B$ injects into its completion by faithful flatness
\cite[Tag 00MC]{scStacks}, so it too is reduced. The local analytic
Nullstellensatz \cite[Chapter II, (4.22)]{scDemailly}
now gives the actual ideal $P\mathbb C\{y\}$ for the holomorphic
germs vanishing on this locus.

The distinction matters because the same assertion of reducedness
would generally be false for the quotient obtained after restricting
the equations to the parameter line. We first express each residual
as a finite sum of ambient equations with holomorphic coefficients,
and only then substitute the affine family. This order retains the
nilpotents in the contact example. The final descent of ideal
containment takes place in the parameter ring, where faithful
flatness of its completion holds whether or not the quotient by the
prescribed ideal is reduced.

\subsection{A line of exponential contact}\label{a-line-of-exponential-contact}

There is a smaller special construction. Use homogeneous variables \(x_0,\ldots,x_k\) and impose

\[
(x_i-x_0)(x_i+x_0)=0\quad(1\le i\le k),\qquad
x_0\left(\sum_{i=1}^k 2^{i-1}x_i-tx_0\right)=0.
\]

There is no point at \(x_0=0\). The \(2^k\) possible signed sums are distinct, so any polynomial separating a negative table on this line from the smoothable locus has degree at least \(2^k\). For a nonreduced variant instead use \(x_1=t x_0\) multiplied by each coordinate, \(x_{i+1}x_0=x_i^2\) for \(1\le i<k\), and \(x_k^2=0\). At infinity the square equations successively kill \(x_k,\ldots,x_1\). In the affine chart the scheme is \(t^{2^k}=0\). The same incidence and extraction proof gives exactly this ideal on the line.

In both examples one may omit the repeated labels and difference checks whenever a matrix coordinate enters at most a fixed small number of equations. For the first example replace the equal-square conditions by the adjacent chain \(x_i^2=x_{i-1}^2\). Now each coordinate affects at most three checks, also in the second example by inspection. Use one label per symmetric coordinate with its full check column, and a separate hyperbolic pair for each supported entry, including entries that can specialize to zero. The frame proof is unchanged. For the inclusion via universal incidence in the second example, keep the sparse supports and add a free \(x_0^2\) coefficient to each equation. If this overloads the first column, use one label per supported entry joined by the same difference checks as in the affine family, and a single label for any empty column. There are still only \(O(k^2)\) labels. This gives \(n=O(k^2)\) and \(L=O(k^4)\), so the degree and contact bounds are \(2^{\Omega(L^{1/4})}\).

\subsubsection{Two explicit tests of multiplicity}\label{two-explicit-tests-of-multiplicity}

For \(k=2\) the signed sums on the first line are \(-3,-1,1,3\). If a polynomial in the table coordinates vanishes on \(\mathcal S_L\), its restriction is divisible by
\[
                      (t^2-1)(t^2-9).
\]
Indeed each of the four evaluations is zero and the roots are distinct. There exists such a polynomial nonzero at a chosen point of the line outside the locus by closedness. Affine-linear substitution does not increase degree. In higher dimension the distinctness follows by considering the largest power of two at which two sign choices differ. Its contribution to the difference exceeds the sum of all smaller possible contributions. This proves the lower bound for \emph{any} polynomial that separates a specified negative point of the line.

For the contact example take \(k=2\) again. In the chart \(x_0=1\) the relations successively give \(x_1=t\), \(x_2=t^2\) and \(t^4=0\). Modulo \(t^3\) all equations hold with these values, as they do modulo \(t^4\). Modulo \(t^5\) the last equation fails. To pass from this incidence calculation to exactly fourth-order contact of the table line, one needs the reverse ideal inclusion established by local extraction. It shows that the restricted equations generate \((t^4)\), so at least one has order precisely four. Vanishing just at the closed point could not distinguish any of these orders.

For clarity on the size estimate, in the sparse construction list separately the occurrences of each monomial in the allowed coefficient pattern. A monomial with \(r>0\) occurrences receives \(r\) labels connected by \(r-1\) paired differences. An unused monomial still receives one label for its original block. The first label contributes the original symmetric matrix, each supported coefficient is placed on its own equation entry, and the first diagonal label also contributes the distinguished diagonal. Each label touches at most two difference pairs. The proof for the full rectangle of labels used only these properties and equality along each path. For the contact equations the products of the first linear equation by all variables contribute \(O(k)\) occurrences. The recursive square relations and final zero test also contribute \(O(k)\). Allowing the independent \(x_0^2\) coefficients adds at most one occurrence per equation. The unused monomials cost at most \(\binom{k+2}{2}\) labels. These counts give the stated bound even with both coordinates of every difference pair included.

\section{One algebra, every order of simultaneous powers}\label{one-algebra-every-order-of-simultaneous-powers}

Let \(A\) be a commutative associative unital algebra of length \(L\) over a characteristic-zero field. For \(r\ge2\) consider the vector-valued homogeneous form

\[
F_r(x)=x^r\in A.
\]

A simultaneous decomposition of length \(s\) is \(\sum_{j=1}^s a_j\ell_j(x)^r\), with \(a_j\in A\) and linear forms \(\ell_j\). Thus all \(L\) output coordinates use one list of powers. Its polarization is the \(r\)-input product tensor.

\begin{theorem}[Simultaneous powers]\label{thm11}
 The following tests are equivalent for each \(r\).

\begin{itemize}
\tightlist
\item
  The algebra has a split formal smoothing.
\item
  \(F_r\) admits a split formal approximation of length \(L\) by simultaneous powers.
\item
  The polarized product admits a split formal approximation by \(L\) unrestricted simple tensors.
\end{itemize}

Here approximation means a sum over the Laurent series field whose coefficients as a tensor are regular with the required special value. The same equivalences hold for ordinary complex border rank and for real Euclidean split limits, using the corresponding meaning throughout. The threshold \(L\) is minimal because fixing all but one input at the unit gives the identity.

\end{theorem}

In split coordinates \(F_r\) is the list of coordinate powers, which proves the forward implication. Polarization gives unrestricted simple tensors. Contract \(r-2\) inputs at the unit to obtain a length-\(L\) approximation to multiplication. Write the approximating tensor as a family of matrices \(T(x)\), with \(e\) the fixed original unit. Then \(T(e)\) is invertible over the power series ring. In a length-\(L\) presentation this forces the output vectors and second-factor covectors to be bases and the first covectors nonzero at \(e\) over the fraction field. Thus

\[
D(x)=T(e)^{-1}T(x),\qquad P(x)=D(x)e
\]

give diagonal operators in the second covector coordinates and a linear map \(P\) reducing to the identity. The operators fill the diagonal algebra since \(P\) is invertible. Transport its product by evaluation at \(e\). The resulting table \(D(P^{-1}x)y\) is regular with the desired reduction and is generically split. The same proof uses continuity and open invertibility for numerical limits.

\subsection{Binding multiplication tensors}\label{binding-multiplication-tensors}

\begin{proposition}
For each fixed $r\ge2$ it is NP-hard to decide whether the polarized $r$-fold product of a rational algebra of the type in Theorem \ref{main} has complex border rank $L$. It is also NP-hard to test simultaneous border length $L$ for its coordinate powers. For $r=2$ the input tensors can be taken concise and binding.
\end{proposition}

Indeed contraction at \(r-1\) copies of the unit is the identity. In particular the output and each input have full flattening rank. For \(r=2\) contraction at either input gives an invertible map on the other input, which is the binding condition. Writing down the entries of the product takes polynomial time for fixed \(r\) by repeated multiplication. The reduction now follows from the numerical equivalence above and Theorem \ref{main}. This argument concerns a list of coordinate forms. Taking a single linear combination of the list can destroy the information supplied by the unit.

Here is a direct verification of the normalization used in the reverse implication. Suppose a nearby bilinear map has the presentation
\[
                  T(x)y=\sum_{j=1}^L \alpha_j(x)\beta_j(y)c_j .
\]
Let \(C\) have columns \(c_j\) and let \(B\) have rows \(\beta_j\). Then
\[
 \begin{aligned}
 T(e)&=C\operatorname{diag}(\alpha_j(e))B,\\
 D(x)&=B^{-1}\operatorname{diag}
             \left(\alpha_j(x)/\alpha_j(e)\right) B .
 \end{aligned}
\]
No invertibility of a factor is assumed before the first equation. Since the three matrices there are square, invertibility of the product forces all three invertible. Put \(v=Be\). In these coordinates the map \(P\) sends \(x\) to the vector with entries \(v_j\alpha_j(x)/\alpha_j(e)\) after application of \(B\). Invertibility of \(P\) therefore implies that every \(v_j\) is nonzero. It follows that
\[
        \big(BD(P^{-1}x)y\big)_j=(Bx)_j(By)_j/v_j .
\]
Division of the \(j\)th coordinate by \(v_j\) gives an explicit isomorphism of the normalized product with the split algebra. Although the matrix \(B\) or the entries of \(v\) may have poles in an approximation, the product formula written using only \(T(e)^{-1}\) and \(P^{-1}\) is regular at the limiting multiplication. Indeed at that point \(T(e)\) and \(P\) are both the identity. This proves the limiting assertion and explains the availability of a regular retraction near the products of interest.

For comparison a rank bound strictly above \(L\) gives rectangular matrices in the factorization of \(T(e)\). Invertibility then no longer forces a basis of output vectors or of second covectors. The argument gives no gap in approximation ratio for these binding tensors. The decision threshold in the proposition is exact.

\subsection{Exact preservation of the section ideal}\label{exact-preservation-of-the-section-ideal}

For each family in the section theorem the map to \(F_r\) is still affine-linear for every fixed \(r\), since on writing \(x=\alpha e+v\) with \(v\) in the radical,

\[
x^r=\alpha^r e+r\alpha^{r-1}v+\binom r2\alpha^{r-2}v^2 .
\]

It remains injective by contraction. The prescribed ideal of the section is unchanged for both the reduced simultaneous border locus and the unrestricted rank-\(L\) border locus of polarized tensors.

Indeed the polynomial map from arbitrary products to their iterated products, with fixed parenthesization and symmetrization in the inputs, sends split products to simultaneous powers of length \(L\). Therefore every equation of either target pulls back into the smoothability ideal. Conversely near any family point contract at \(e\) and apply the rational reconstruction above. This is regular on the open subset where the two inverses exist. It sends actual length-\(L\) sums in that open subset to split products, hence their reduced closure there into the reduced smoothability locus. Its composite on the given algebras is the identity. Pulling back local equations gives the reverse ideal inclusion after localization. At points outside the locus the ideals are both locally the unit ideal by the equivalence. This proves global equality by localization.

Consequently every fixed order inherits the contact and degree bounds as well as the split tests over extensions. Here increasing the order means taking more inputs in the same algebra. No assertion about cancellation of tensor products of algebras is needed.

For comparison, if \(A\) has a functional \(\lambda\) with \(\lambda(xy)\) nondegenerate, the single form \(\lambda(x^r)\) for \(r\ge3\) suffices over \(\mathbb C\). In split coordinates it is a weighted sum of powers. Conversely, polarize and contract to three inputs at the unit, then identify the last dual factor with \(A\) by that pairing. This recovers multiplication. The constructed algebras generally lack such a pairing because their socle has dimension greater than one. This argument for lists does not provide a reduction to a single scalar cubic.

\subsection{Scalar powers and partial symmetry}

For a unital multiplication tensor the equivalence between minimal
border rank and smoothability is due to Bl\"aser and Lysikov
\cite[Theorem~3.2 and Corollaries~3.3, 3.6]{BL}. For a concise tensor
with an invertible slice satisfying the corresponding Strassen
equations, Jelisiejew, Landsberg and Pal
\cite[Proposition~2.3]{JLP} relate the binding property to a cyclic
module and to an algebra multiplication tensor. In our case the unit
already supplies the requisite slices and a cyclic vector. We track
where the denominators in the inverse-slice calculation are units
because we want to pull equations back before taking any radicals.

There is another way to associate a short local algebra to a partially
symmetric tensor. Flavi, Jelisiejew and Micha{\l}ek
\cite[Proposition~5.8 and Theorem~5.9]{FJM} realize such a tensor
as a restriction of a multiplication tensor and obtain smoothability
with a padding parameter determined by the partially symmetric border
rank. A restriction allows one to forget coordinates. The converse
we need concerns the full multiplication table at its exact dimension.

A distinction arises already in degree three between a list and a
single form. Let $W=\mathfrak m^2$ and choose a linear functional
$\lambda:A\to\mathbb C$. For $w\in W\cap\ker\lambda$ and
$x=\alpha e+v$ with $v\in\mathfrak m$,
\[
 \partial_w\lambda(x^r)=r\lambda(wx^{r-1})
                      =r\alpha^{r-1}\lambda(w)=0 .
\]
Since $\dim W=m$, there are at least $m-1$ independent such
directions. A single scalar projection of the output therefore loses
conciseness in every degree. By contrast the list has derivative
$r\,\mathrm{id}_A$ at $e$ and hence loses no input direction.
This explains why the high-degree classification of concise scalar
forms of minimal symmetric border rank by Flavi, Obcowska and
Seynnaeve \cite[Corollary~3.12]{FOS}, in the range of degree at least
the number of variables minus one, does not turn our simultaneous
problem into a Gorenstein one.

\begin{proposition}[A comparison on the fixed-unit slice]\label{retraction}
Fix a nonzero vector $e$ on the complex $L$-space. Let $X_e$ be the
affine space of commutative bilinear products with two-sided unit $e$,
without imposing associativity. Let $Y$ be the reduced closure of
split products in the full space of bilinear maps. For each $r\ge2$
map $X_e$ to symmetric $r$-input maps by averaging the left-associated
product over the input permutations. Denote this polynomial map by
$f_r$. Then the following ideals on $X_e$ coincide:
\begin{enumerate}
\item the restriction of $I(Y)$,
\item the pullback by $f_r$ of the ideal of the reduced closure of
sums of $L$ unrestricted simple tensors,
\item the pullback by $f_r$ of the ideal of the reduced closure of
sums of $L$ simultaneous powers.
\end{enumerate}
\end{proposition}

\begin{proof}
The polynomial formula for $f_r$ extends to every bilinear product.
For split products the formula in a splitting basis is a list of
pure powers. Pulling equations back and then restricting to $X_e$
shows that the third ideal is contained in the first. The second
is contained in the third by polarization.

For the remaining inclusion contract $r-2$ inputs with $e$ and use
the normalization $T\mapsto ((x,y)\mapsto D(P^{-1}x)y)$ above.
The two invertibility conditions define an open set containing the
whole image of $X_e$. Indeed contraction there recovers the original
product since any parenthesized word containing just $x,y$ and copies
of $e$ reduces to $xy$ by commutativity and the unit law.
Both matrices to be inverted are the identity on this image.

On the open set the normalization carries actual sums of $L$ simple
tensors to split products by the displayed diagonal calculation.
It therefore carries their reduced closure there into $Y$.
Pulling back any equation of $Y$ gives a function in the localized
ideal of the unrestricted border locus by reducedness. Its pullback
along $f_r$ is the restriction of the original equation since the
normalization is the identity on the image after contraction.
This proves the reverse inclusion locally everywhere on $X_e$ and
hence globally.
\end{proof}

The equality can itself be pulled back along maps from nonreduced bases.
No choice of splitting basis on such a base is asserted.

\section{Local geometry of the auxiliary construction}\label{local-geometry-of-the-auxiliary-construction}

This result concerns reduced complex analytic germs. Write \(\mathcal P_j\) for the closure of the \(d\)-tuples diagonal in a common orthogonal basis of a \(j\)-space with a fixed nondegenerate symmetric form. Keep the first form \(Q_0\) fixed on the \(N\)-space \(E\). Inside tuples of \(Q_0\)-self-adjoint operators write \(\mathcal S\) for the reduced locus where the corresponding algebra in the configuration criterion is smoothable, restricting to independent form lists.

Take a tuple \(M\in\mathcal P_m\) of nilpotents and its assembled tuple \(A\) from the auxiliary construction, with \(a\) auxiliary nodes and \(L=a+m=N+d+2\). Write \(o_j=j(j-1)/2\).

\begin{theorem}[Analytic germ]\label{thm12}
 The germ of \(\mathcal S\) at \(A\) is analytically isomorphic to the germ of \(\mathcal P_m\) at \(M\) times a smooth factor of dimension

\[
o_N-o_m+ad+L-d-2 .
\]

\end{theorem}

In particular singularity versus smoothness and tangent dimension minus local dimension are preserved. This compares two particular loci. It does not assert that arbitrary scheme singularities occur on the full Hilbert scheme.

\subsection{An incidence germ}\label{an-incidence-germ}

Fix the ambient metric of the assembled extension. Consider triples \((D,h,\theta)\) near the constructed triple with \(D\in\mathcal P_L\), a vector \(h\) satisfying

\[
(h,h)=(h,D_i h)=0,\qquad \det ((D_i h,D_j h))\ne0,
\]

and an isometry \(\theta\) from \(E\) to the quotient from the configuration criterion. Use reduced structures. The quotient pairings give a holomorphic map to tuples on \(E\).

First compute this germ by splitting off the auxiliary spectrum. A generic linear combination separates all the auxiliary joint eigenvalues from one another and from zero. The associated contour projectors depend holomorphically on nearby tuples. They are self-adjoint and give mutually orthogonal nondegenerate summands. On these summands all operators act blockwise by commutation. Nearby orthogonal decompositions into the labelled lines and the \(m\)-space form a smooth germ of dimension \(o_L-o_m\), with local orthogonal frames obtained by projection and local Gram square roots. In those frames the line eigenvalues vary freely and the remaining block lies in \(\mathcal P_m\), by restricting approximants. Conversely arbitrary such blocks can be approximated by orthogonally diagonal tuples while keeping the lines fixed. Thus the germ of \(\mathcal P_L\) here is the product of \(\mathcal P_m\) with a smooth factor of dimension \(o_L-o_m+ad\).

The \(d+1\) vector equations have independent derivatives in \(h\), represented by \(2h,2D_i h\). Hence they add \(L-d-1\) free coordinates. The quotient metrics admit local isometric frames, giving another \(o_N\). Altogether the incidence germ is \(\mathcal P_m\) times a smooth factor of dimension \(o_L-o_m+ad+L-d-1+o_N\).

\subsection{The other projection}\label{the-other-projection}

Every nearby incidence point maps to \(\mathcal S\). To see this, approximate \(D\) by orthogonally diagonal tuples and solve the vector equations nearby by the implicit function theorem. Choose \(d+1\) auxiliary lines with affinely independent eigenvalue vectors. The coordinates of \(h\) on these lines stay nonzero. For each approximant separately perturb the remaining coordinates in its eigenbasis to be nonzero, correcting the selected squared coordinates by the invertible affine evaluation matrix. Local square roots give arbitrarily small corrections in the original space since the approximant is now fixed. The quotient frames extend continuously, so the configuration criterion and closedness apply.

Conversely on \(\mathcal S\) near \(A\), the chart of the reconstruction argument supplies a holomorphic section into the incidence germ. Indeed a nonzero commutator minor persists there. Along split configuration limits all reconstruction equations hold and the chosen entries for normalizations stay nonzero. The normalized blocks converge by the formulas, giving a tuple in the orthogonal principal closure: the decompositions are orthogonal for the varying block metrics, which can be identified with the fixed metric by local square roots. This constructs the section, with \(h\) the distinguished null vector and \(\theta\) given by the chosen \(E\) summand.

The remaining incidence coordinates are an ambient isometry and one scalar. More explicitly, normalize \(h\) by fixing a nonzero entry of \(G\) using the local square root at the chosen triple. Choose the dual isotropic \(f\) with the trace condition, unique by the translation formula in the configuration criterion. Lift \(\theta\) perpendicular to \(h,f,D_i h\). These vectors and the lifted frame determine an ordered basis with Gram matrix fixed by the reconstructed data. The sign of the intertwiner is the nearby one. Hence its matrices of \(D_i\) coincide with the reconstructed matrices. Comparing with the section gives a unique ambient isometry near the identity. All choices are holomorphic and invertible by applying the isometry and undoing the scaling. Consequently the incidence germ is also \(\mathcal S\) times a smooth factor of dimension \(o_L+1\).

To cancel the common smooth coordinates, in a germ isomorphism \(X\times\mathbb C^u\simeq Y\times\mathbb C^v\) with \(v\ge u\), choose \(u\) linear functions in an ambient embedding of the first germ whose differentials are invertible on its smooth factor and surjective on the transported second smooth factor. Both conditions are nonempty open conditions on the functions. Their zero locus is \(X\) on the first side and \(Y\times\mathbb C^{v-u}\) on the second by the implicit function theorem in the smooth variables. Subtracting the dimensions above proves the formula.

\subsection{A local inverse on the incidence space}

We give explicit coordinates for the smooth factors. The frame calculation is related to the use of a basis and generators in \cite[\S3, Lemma 3.4]{rcJS}. The quotient frame here is isometric and the distinguished vector is isotropic, so one must check which transformations of the normalized extension remain free.

Let $s$ denote the holomorphic section just constructed and let $p$ send an incidence triple to its compressed tuple. At the base point $G=I$. For a nearby triple $x=(D,h,\theta)$ put
\[
   \lambda(x)=((D_1h,D_1h))^{1/2}
\]
using the branch equal to one at the base point. Pass to $h'=h/\lambda(x)$ and $e'_i=D_i h'$. This leaves the quotient space and $\theta$ unchanged, and gives the normalization $G_{11}=1$. Choose the dual isotropic vector as follows. Project the old dual vector off the span of the $e'_i$ using their invertible Gram matrix. Divide by its pairing with $h'$, then subtract half its new norm times $h'$. This gives a holomorphic preliminary choice $f_0$ with the required pairings. The complement of $h',f_0,e'_i$ identifies with the quotient. In that complement choose
\[
                 v=\frac{1}{d}\sum_{ij}G^{ij}B_{ij}
\]
for the preliminary columns. The replacement $f_0\mapsto f_0+v-(v,v)h'/2$ imposes the trace condition. Uniqueness follows since any other isotropic vector with these pairings differs from $f_0$ by such a translation. Lifting the ordered $\theta$-frame in the resulting complement gives a basis matrix $B(x)$ together with $h',e'_i$ and the corrected dual.

The metric and intertwiner calculations only used the commutation and normal form identities once the rank minor was fixed. They apply to the actual triple $x$ without assuming it diagonalizable. For $x$ sufficiently close, both $B(x)$ and $B(s(p(x)))$ therefore give the same block matrices and the same ordered Gram matrix. The intertwiner sign agrees because the chosen nonzero entry is close to the same prescribed value. Thus
\[
       g(x)=B(x)B(s(p(x)))^{-1}
\]
is an ambient isometry, and the chart is $x\mapsto(p(x),g(x),\lambda(x))$. Its inverse takes a section value, conjugates the operators by $g$, transports the quotient frame by the induced isometry, and multiplies the transported distinguished vector by $\lambda$. Indeed the trace-normalized dual vector is unique, so the corrected basis changes equivariantly under this operation even though the preliminary choice need not do so. Any isometry acting trivially on the normalized triple fixes an ordered basis. In particular the local dimension count has no unaccounted stabilizer. A simultaneous change of signs outside this chart does not alter the germ.

\subsection{An independent dimension check}

The locus $\mathcal P_m$ has dimension $o_m+md$ for $m\ge 1$. To see this, use the ordered $d$-tuples of diagonal entries and an orthogonal basis. A generic first operator has distinct eigenvalues, so the ordering and the signs of the normalized eigenvectors are the only finite ambiguity. The determinant-one group suffices by a sign change and is irreducible over $\mathbb C$. The closure is therefore irreducible of the indicated dimension, and the local dimension at any closed point is the same. For $m=0$ the dimension is zero.

The product formula now predicts
\[
                 \dim_A\mathcal S=o_N+Ld+L-d-2 .
\]
One can recover this number before cancelling the smooth coordinates. On the incidence space choose a tuple with distinct first eigenvalues. It has $o_L+Ld$ parameters. Such tuples occur arbitrarily near the constructed one by approximation and perturbation of diagonal entries. The implicit equations on $h$ and the quotient frames add $L-d-1+o_N$ parameters, and the explicit chart removes $o_L+1$. This gives the same number. In particular the scalar used to normalize $h$ must be removed exactly once.

The cancellation argument can also be carried out when either factor has a singular base point. Embed the first germ in a smooth ambient space with its displayed smooth coordinates. A transported smooth direction from the second germ remains a tangent direction of the first because the germ map has an inverse. Every linear functional on that tangent space extends to the ambient tangent space. Hence the two full-rank conditions in the argument are open dense in the same space of linear maps. In applying the implicit function theorem on the second side, first extend the transported functions to a smooth embedding of the second product, solve for the chosen smooth coordinates there, and then restrict the other coordinates to the given germ. This explains why no differentiability assumption on the singular factor is needed.

\section{Field extensions as resources}\label{field-extensions-as-resources}

A split smoothing can become possible after extending the ground field. The following construction assigns an exact computational meaning to independent quadratic extensions. It requires no undecidability hypothesis.

\begin{theorem}[Field extensions]\label{thm13}
 Choose distinct rational primes \(p_1,\ldots,p_m\). Given a monotone Boolean circuit \(C\) with constants, AND and OR, construct a single rational algebra \(A\) of polynomial table size such that for every characteristic-zero field \(k\),

\[
A\text{ has a split formal smoothing over } k
\quad\Longleftrightarrow\quad
C\big([p_1\in k^{\times2}],\ldots,[p_m\in k^{\times2}]\big)=1.
\]

In particular for \(k_S=\mathbb Q(\sqrt{p_i}:i\in S)\) the successful subsets are exactly the up-set of the circuit. Every finite antichain is the set of minimal successful subsets for one table. The construction takes polynomial size in the circuit description even when the antichain is exponentially larger.

\end{theorem}

\textbf{Proof.} Give each wire a variable \(b\) with \(b^2=sb\) for a homogenizing variable \(s\). For input \(i\) impose \(y_i^2=p_i b_i^2\). Require constants and the output by homogeneous linear equations multiplied by every coordinate. Use \(s c=ab\) for AND and \(s c=s(a+b)-ab\) for OR. At \(s=0\) every wire and then every \(y_i\) vanishes. In the affine chart each input can be activated only if the corresponding square root exists. The available inputs may be left inactive. By monotonicity there is an accepting assignment precisely when the full set of available inputs accepts. Apply the affine family.

For the asserted fields, the square classes of the primes are independent by valuations. More explicitly, when adjoining \(\sqrt p\) to a field without it, \((a+b\sqrt p)^2\) in the old field forces \(ab=0\). Thus an old element becoming square was either square already or \(p\) times a square. Induction gives the exact input set \(S\). A disjunction of the conjunctions specified by the members of an antichain realizes precisely its upward closure.

For a concrete example take the condition that at least \(r\) of the \(m\) roots are available. Prefix thresholds satisfy

\[
T_{i,j}=T_{i-1,j}\ \lor\ (T_{i-1,j-1}\land b_i)
\]

with threshold zero always true and positive thresholds on an empty prefix false. This uses \(O(mr)\) gates, yet the minimal successful sets number \(\binom mr\). At \(r=\lfloor m/2\rfloor\) this is at least \(2^m/(m+1)\). The same thresholds hold for the simultaneous power tensors.

\subsection{Composition and optimization}\label{composition-and-optimization}

For arbitrary projective quadratic systems put the two systems on disjoint variables and impose all their equations. Either block may vanish, so a nonzero common point exists exactly for the OR of the two field-point tests. AND uses a matrix of Segre variables with all two-row minors zero. Impose the first system on each column and the second on each row. A nonzero rank-one matrix gives nonzero witnesses in both directions and conversely their outer product works. Applying the affine family realizes these operations on the smoothing predicates represented by those systems.

Even optimizing over prime sets is hard. Given a graph, use \(\bigwedge_{ij\in E}(b_i\lor b_j)\) with one prime per vertex. The minimum number of adjoined roots is the minimum vertex-cover size. In fact the minimum degree of \textbf{any} number field admitting a split formal smoothing of this table is \(2^{\tau(G)}\). Every accepting field contains the multiquadratic field of a cover, of degree \(2^{|S|}\) by the same independence argument. Conversely a minimum cover supplies such a field. Isolated vertices do not affect the formula. Polynomial-size prime lists can be obtained by sieving using the standard bound on the \(m\)-th prime.

\subsection{The threshold decision problem}

Here is the precise version of the degree consequence. The decision
input consists of a rational table and an integer $D$ in binary.
The question is whether some number field of degree at most $D$
admits a split formal smoothing of that table. This is NP-hard even
among tables that are smoothable over $\mathbb C$.

Indeed, take an instance $(G,h)$ of vertex cover
\cite[Main Theorem, problem 5]{scKarp}, with $0\le h\le m$ and
$m$ vertices. Use the first $m$ primes and the monotone circuit for
covering all edges. The prime list takes polynomial time to generate
because the corollary to Theorem 3 of \cite{scRS} gives
$p_m<m(\log m+\log\log m)$ for $m\ge6$. The remaining cases use a
fixed list. Take $D=2^h$, which has $h+1$ binary digits. Over
$\mathbb C$ all inputs are available, and the circuit accepts. Over a
number field $K$, let $S$ be the set of indices whose primes are
squares in $K$. The multiquadratic extension generated by square roots
for $S$ has degree $2^{|S|}$, by the elementary computation above or
the exponent-two case of Kummer theory
\cite[Theorem 5.30]{scMilne}. It embeds in $K$. Thus $|S|\le h$ for
an accepting field of the allowed degree, and $S$ is a cover.
Conversely any cover of size at most $h$ supplies such a field. This
is a many-one reduction, without assuming that one can enumerate
negative instances of the field-existence question.

For example, on a triangle with vertex primes $2,3,5$ the three
minimal sets of roots each have size two, and the minimum field
degree is four. The field $\mathbb Q(\sqrt6)$ does not activate
either of the first two inputs, despite making their product a
square. Even a degree-four field containing only one of the three
prescribed square roots fails. The degree test is existential over
fields, and the equalities of square classes used by the circuit are
individual ones.

\section{Low-dimensional checks of the reconstruction}\label{low-dimensional-checks-of-the-reconstruction}

We finish with a reproducible calculation at \(d=5\), the first dimension covered by the sign-character argument. This supplies a small example of the linear systems in the proof. The general proof does not use a rank extrapolation from this example.

\subsection{A model with fourteen traceless coordinates}\label{a-model-with-fourteen-traceless-coordinates}

Put \(G=I_5\). Use the following ordered basis of the traceless symmetric matrices, ordering the last ten pairs lexicographically:
\[
 E_{ii}-E_{55}\quad (1\le i\le4),\qquad
 E_{ij}+E_{ji}\quad (1\le i<j\le5).
\]
To read coordinates of a traceless symmetric matrix take its first four diagonal entries and its strict upper triangle in that order. The matrix of the Frobenius form and a scaled inverse are
\[
 \begin{aligned}
 H&=(I_4+\mathbf 1\mathbf 1^t)\oplus 2I_{10},\\
 U&=(10I_4-2\mathbf 1\mathbf 1^t)\oplus5I_{10}.
 \end{aligned}
\]
In particular \(UH=10I_{14}\). For each pair form \(R_{ij}\) by taking as its columns the coordinates of \(K_{ij}X-XK_{ij}\) as \(X\) runs over the basis. Set \(R_{ji}=-R_{ij}\) and \(R_{ii}=0\). For instance \(R_{12}\) carries the first diagonal basis element to \(-(E_{12}+E_{21})\) and the second to its negative relative to that image. It carries \(E_{12}+E_{21}\) to \(2(E_{11}-E_{22})\). In particular it is skew for \(H\), although the array in these coordinates is not skew under ordinary transpose.

The matrix of the model bivector as a map on dual coordinates is \(R_{ij}H^{-1}/2\). If the unknown symmetric form is \(2S\), the metric equation becomes, after clearing the common denominator,
\[
\begin{aligned}
 R_{ij}US R_{kl}-R_{kl}US R_{ij}
 =10\big(&g_{jk}R_{il}-g_{ik}R_{jl}\\
         &-g_{jl}R_{ik}+g_{il}R_{jk}\big).
\end{aligned}
\]
Here \(S=H,g=I_5\) is a solution, visible directly from the rotation brackets. There are \(105+15=120\) unknowns. Taking the \(45\) unordered pairs of distinct generators and all \(196\) output entries per pair gives \(8820\) scalar rows before discarding zeros.

\subsection{Row reduction recipe}\label{row-reduction-recipe}

The following ranks can be checked using only residues modulo \(101\). The common image has dimension \(14\). The homogeneous metric matrix has rank \(119\). The equations \(R_{ij}T-TR_{ij}=0\) in the \(196\) entries of an arbitrary square matrix have rank \(195\).

Here are full instructions specifying the finite matrices and elimination. For the metric system form a column for each symmetric basis matrix of \(S\) with \(g=0\), then one for each symmetric basis matrix of \(g\) with \(S=0\). Use \(E_{ab}+E_{ba}\) for \(a\le b\), including twice a diagonal unit. Evaluate the left side minus the right side, flatten in row order and concatenate the outputs for the \(45\) pairs. For the commuting system use each individual matrix unit for \(T\) and concatenate the ten flattened commutators. For the image test concatenate the ten operator arrays horizontally.

\begin{verbatim}
Start with an empty dictionary D.
For each row v of the matrix, reduced modulo 101:
    While v has a nonzero entry:
        j = first position with v[j] nonzero
        If j is absent from D:
            D[j] = (v[j]^99 times v) modulo 101
            Leave the while loop
        Otherwise:
            v = (v - v[j] times D[j]) modulo 101
Return the number of keys in D.
\end{verbatim}

The exponent \(99\) computes a multiplicative inverse in this prime field. The first nonzero index increases strictly at each subtraction. Every stored row has leading entry one at a distinct position, so the count is the rank. The finite ranks give lower bounds over the rationals by nonzero minors. The exhibited metric solution and the identity intertwiner give matching upper bounds. This also checks that using the Frobenius matrix rather than treating the chosen coordinates as orthonormal produces the required single free scalar.

\subsection{A concrete compression in the same dimension}\label{a-concrete-compression-in-the-same-dimension}

For \(d=5\) each translate has \(21\) nodes. With no added tuple summand the full space has dimension \(42\) and the quotient has dimension \(35\). The trace-free quadratic image therefore occupies \(14\) of these \(35\) dimensions. This example makes the two dimensions in reconstruction visibly different. The metric equation acts on the smaller space and the columns \(r_i\) of the final system still have \(35\) entries each.

Consider the traceless quadratic \(z_1^2-z_2^2\). On either translate, the second difference in the first direction is \(2\), whereas every affine function has second difference zero. Thus the associated compressed column \(B_{11}-B_{22}\) is nonzero. Similarly the mixed difference in directions one and two detects \(z_1z_2\). The second differences distinguish the four diagonal differences and the ten mixed differences distinguish the off-diagonal coordinates. They vanish on affine functions, which is precisely the ambiguity left after the pairing against \(h\) has eliminated \(f\). This gives a direct interpolation check of the common-image dimension in the example.

Adding a zero tuple on a single line raises both the ambient length and the quotient dimension by one without changing those fourteen directions. The first operator now has an isolated eigenvalue zero of multiplicity one. The contour in the necessity proof can be taken to be the unit circle, since all first coordinates of the auxiliary nodes are at least three. For an arbitrary nilpotent added summand the same circle works, even when the eigenvalue has nontrivial Jordan blocks. Indeed on that summand
\[
            (zI-M_1)^{-1}=\sum_{j=0}^{n-1}z^{-j-1}M_1^j .
\]
Only the zeroth power of \(M_1\) contributes to the contour integral divided by \(2\pi i\). The auxiliary diagonal resolvent has no pole inside. This explains why the separation step only uses the spectrum at the constructed extension and continuity on the contour, without any diagonalizability hypothesis on the limiting added summand.

\subsection{Checking the two weight constructions on the same nodes}
The preceding computation used model bivectors. One can also start
from the $42$ nodes and recover the dimensions without constructing
a rotation matrix. This checks the moment normalization, the quotient
by constants and the passage from product forms to commutators in
one calculation. Here are data for reproducing it.

Order the $21$ displacements within each translate as
$0,u_1,\ldots,u_5,2u_1,\ldots,2u_5$, followed by the ten $u_i+u_j$
in lexicographic order with $i<j$. Put the translate by $3\mathbf1$
first. Let $M$ have one column per node, with rows given by $1$, the
five coordinates, then the fifteen monomials $p_i p_j$ with $i\le j$
in lexicographic order. The right side of the moment system has a
one on the five square rows and zero elsewhere.

\paragraph{Integral quotient columns.}
Take $t=1$ in Proposition~\ref{rd:unary}. The first $21$ doubled
weights are all two. In the second translate the doubled weights
are constant within the four types of displacement:
\[
\begin{array}{c|rrrr}
 \text{type}&0&u_i&2u_i&u_i+u_j\\ \hline
 \text{multiplicity}&1&5&5&10\\
 2\lambda&-8257&3132&-365&-562 .
\end{array}
\]
For instance, for the origin cardinal polynomial the three possible
sums of the shifted coordinates are $-20,-19,-18$ with multiplicities
$1,5,15$. Thus the doubled weight is
$5-2(231+5\cdot210+15\cdot190)=-8257$.
For the constant moment the weighted sum is
$42-8257+5\cdot3132-5\cdot365-10\cdot562=0$.
Using $\lambda$ rather than $2\lambda$ gives the identity matrix
in the second moment. Form the $36$ columns $z_p$ in the order of
the nodes outside the first six and discard the first of those columns.

\paragraph{Independent affine solve.}
For comparison work modulo $1009$ and assign the weights $1,\ldots,21$
in order to the second translate. Solving with the first $21$ columns
of $M$ gives the first-translate weights
\[
\begin{aligned}
 (&868,618,857,7,126,245,850,801,768,743,718,\\
  &729,696,671,646,645,620,595,586,561,536).
\end{aligned}
\]
Let $A$ consist of the first six rows of $M$ with column $p$ multiplied
by its weight. Split $A=(A_0\ A_1)$ after six columns. Delete the first
column of $\binom{-A_0^{-1}A_1}{I_{36}}$ to obtain $Z$. The omitted
coefficient of the constant vector in this kernel basis is one.

\paragraph{Readout.}
For each choice of $Z$ form $Q_i=Z^t\operatorname{diag}
(\lambda_p p_i)Z$ with $p_0=1$ and $A_i=Q_0^{-1}Q_i$ for $i>0$.
Reduce all entries modulo $1009$, using $505$ as the inverse of two.
Write $C_{ij}$ here for $[A_i,A_j]$ alone, since the extra invertible
right factor in Section~5 leaves its column space unchanged. Horizontal
concatenation and elimination give
\[
\begin{array}{l|r|ccc}
 &\det Q_0&\operatorname{rk} C_{12}
 &\operatorname{rk}(C_{12}\ C_{13})
 &\operatorname{rk}(C_{ij})_{i<j}\\ \hline
 \text{Integral columns}&622&8&11&14\\
 \text{Affine solve}&412&8&11&14
\end{array}
\]
The determinants depend on the ordered quotient basis. The three
ranks agree with $2d-2$, $3d-4$ and $\binom{d+1}{2}-1$ respectively.
These are arithmetic checks on explicit matrices. The proof in
characteristic zero uses the representation and interpolation
arguments, with no appeal to generic behavior of finite field samples.
\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\renewcommand{\refname}{References\par\nobreak\small\normalfont
Theorem and page numbers refer to the linked versions where available.}

\end{document}